\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in,headheight=15pt]{geometry}
\usepackage{mathpazo,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{placeins}
\usepackage{thm-restate}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[square,numbers]{natbib}
\IfFileExists{alphaurlnat.bst}{\bibliographystyle{alphaurlnat}}{\bibliographystyle{plainnat}}
\usepackage[dvipsnames]{xcolor}
\newif\ifSCshowchanges
\SCshowchangestrue
\definecolor{SCink}{HTML}{9D155C}

\newcommand{\one}{\mathbf{1}}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,shapes.geometric}
\usepackage[most]{tcolorbox}
\usepackage{xurl}
\IfFileExists{t1cmtt.fd}{\IfFileExists{sftt1000.pfb}{}{\usepackage{courier}}}{}
\usepackage[colorlinks=true,allcolors=MidnightBlue,pdftitle={It Ain't Easy Being Santa Claus}]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\usepackage{fancyhdr}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{plain}
\colorlet{scagent}{MidnightBlue!75!black}
\colorlet{scgood}{BurntOrange!85!black}
\colorlet{scgate}{OliveGreen!80!black}
\colorlet{scfree}{Gray!70!black}
\tcbset{keystyle/.style={enhanced,breakable,colback=MidnightBlue!3!white,colframe=MidnightBlue!70!black,boxrule=.6pt,arc=1.5pt,left=8pt,right=8pt,top=2pt,bottom=2pt,before skip=10pt,after skip=10pt}}
\newtcolorbox{problembox}[1]{keystyle,unbreakable,title={#1},colbacktitle=MidnightBlue!8!white,coltitle=black,fonttitle=\bfseries,titlerule=.3pt,toptitle=2pt,bottomtitle=2pt,top=4pt,bottom=4pt}
\newtcolorbox[auto counter,crefname={open question}{open questions},Crefname={Open Question}{Open Questions}]{openquestion}[1][]{
  title={Open Question~\thetcbcounter},
  colback=MidnightBlue!2!white,colframe=MidnightBlue!55!black,
  colbacktitle=MidnightBlue!7!white,coltitle=black,fonttitle=\bfseries,
  boxrule=.45pt,titlerule=.3pt,arc=1.5pt,
  left=9pt,right=9pt,top=5pt,bottom=5pt,toptitle=3pt,bottomtitle=3pt,
  before skip=9pt,after skip=9pt,#1
}
\newcommand{\E}{\mathbb{E}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\posint}{\mathbb{N}_{>0}}
\newcommand{\GF}{\mathbb F}
\newcommand{\eps}{\varepsilon}
\renewcommand{\tilde}{\widetilde}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}
\title{\textbf{It Ain't Easy Being Santa Claus}}
\author{}
\makeatletter
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}\LARGE\bfseries\@title\par\end{center}\vspace{0.4em}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
In the Santa Claus problem, we allocate $m$ indivisible goods among $n$ agents with additive valuations to maximize the minimum utility. Finding the best approximation algorithm for this problem has been a longstanding open question with a large gap between the best approximation factors of $\min\{O(\sqrt{n}),\tilde{O}_{\eps}(m^{\eps})\}$ (both via randomized algorithms) and the best inapproximability factor of $2$ subject to $\mathrm{P} \neq \mathrm{NP}$.

We present a deterministic polynomial-time $O_\eps(n^\eps)$-approximation algorithm for any fixed $\eps > 0$. This algorithm can be modified to achieve an $O(\log^3 n)$-approximation in quasipolynomial time. Both of these guarantees extend to monotone submodular valuations accessed through value queries. Complementing these results, we show that finding a deterministic polynomial-time algorithm with an effectively subpolynomial approximation factor would imply $\mathrm{FPT}=\mathrm{W[1]}$. This nearly resolves the approximability of the problem if we assume $\mathrm{FPT}\ne\mathrm{W[1]}$. We also relate the approximation factor to the time needed to solve SAT. In particular, a deterministic polynomial-time constant-factor approximation would give a $2^{O(N^{3/4})}$-time algorithm for SAT on instances of size $N$.

The hardness construction also has consequences for scheduling and network design. A deterministic polynomial-time $(2-\eps)$-approximation for unrelated-machine makespan minimization, for any fixed $0<\eps<1$, would imply both $\mathrm{FPT}=\mathrm{W[1]}$ and the above SAT running time. A deterministic polynomial-time polylogarithmic approximation for Directed Steiner Tree would give a $2^{O(N^{2/3}(\log N)^{1/3})}$-time algorithm for SAT.

\end{abstract}

\begin{quote}\small\raggedright\noindent
\textbf{Lean verification:}\newline\href{https://github.com/nisarg89/Lean/tree/main/manuscripts/SantaClaus}{\nolinkurl{github.com/nisarg89/Lean/tree/main/manuscripts/SantaClaus}}

\noindent\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra} with human supervision from Nisarg Shah and Vignesh Viswanathan. This manuscript is almost entirely AI generated with some assistance from Claude Opus 5.5 to polish the writing. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}
The Santa Claus problem \citep{bs} is essentially the fair division problem of allocating indivisible goods to agents with heterogeneous valuations so as to maximize the egalitarian welfare, the utility of the worst-off agent \citep{moulin,bcm}. This objective is also called Rawlsian, after the difference principle of \citet{rawls}, and it is one of the most basic fairness criteria in fair division. Santa Claus is also the max-min counterpart of makespan minimization on unrelated machines \citep{lst}. Formally, $n$ agents with additive valuations share $m$ indivisible goods, and the goal is to maximize the minimum utility. 

% , and \citet{cck} call it Max-Min Allocation.

\begin{problembox}{Santa Claus (Additive Valuations)}
\textbf{Input:} $n$ agents, $m$ indivisible goods, and a nonnegative rational value $v_{ig}$ of every agent $i$ for every good $g$, given explicitly with total bit length $L$.\par
\textbf{Output:} an allocation $A_1,\ldots,A_n$, that is, pairwise disjoint bundles of goods.\par
\textbf{Goal:} maximize the minimum utility $\min_i v_i(A_i)$, where $v_i(S)=\sum_{g\in S}v_{ig}$.
\end{problembox}

We study the general, unrestricted version of this problem, in which each agent may value each good arbitrarily. A restricted version, in which each good $g$ has a value $v_g$ and $v_{ig}\in\{0,v_g\}$ for every agent $i$, has also received significant attention, and constant-factor approximations are known for it \citep{hss,aks}. In the further special case of identical valuations, $v_{ig}=v_g$, the optimal value is the maximin share common to all agents \citep{budish}, and a polynomial-time approximation scheme is known \citep{woeginger}. The unrestricted problem has received a lot of attention over the last 20 years. \Cref{tab:prior} summarizes all of the prior work.
% An approximation guarantee can be measured in the number of agents or in the number of goods. 
% Since an instance with a fixed number of agents can contain arbitrarily many goods, a guarantee in terms of the goods can be arbitrarily poor in terms of the agents. 
Before this work, the best deterministic polynomial-time guarantee was $\min\{n,m-n+1\}$ \citep{golovin,bd}. The best randomized polynomial-time guarantees were $O(\sqrt n)$ \citep{chen} and, for every fixed $\eps>0$, $O_\eps(m^\eps\log m)$ \citep{cck}. \citet{cck} also observed that an $O(n^\eps)$-approximation in terms of the number of agents can be obtained in quasipolynomial time. In contrast, the best known inapproximability factor is 2 assuming $P \ne NP$ \citep{bd}. The main question we ask in this paper is whether we can close this gap.

% Much of the literature concerns the restricted version, in which each good has the same value for every agent who values it positively. For that version, constant-factor approximations are known \citep{hss,aks}. The online version, in which goods arrive one at a time and must be allocated on arrival, has also been studied \citep{ks22,hkps}. 

\begin{table}[t]
\centering
\caption{Prior bounds for Santa Claus with $n$ agents and $m$ goods. For algorithms, the last column gives the type of algorithm and its running time. For lower bounds, it gives the assumption or the relaxation to which the bound applies.}\label{tab:prior}
\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Factor} & \textbf{Reference} & \textbf{Algorithm or condition}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Approximation algorithms}}\\
$m-n+1$ & \citet{bd} & Deterministic, polynomial time\\
$n$ & \citet{golovin} & Deterministic, polynomial time\\
$O(\sqrt{n\log n})$ & \citet{ss} & Randomized, polynomial time\\
$O(\sqrt n)$ & \citet{chen} & Randomized, polynomial time\\
$O_\eps(m^\eps\log m)$, fixed $\eps>0$ & \citet{cck} & Randomized, time $m^{O(1/\eps)}\poly(L)$\\
$O(\log^{10}m)$ & \citet{cck} & Randomized, time $m^{O(\log m/\log\log m)}\poly(L)$\\
\midrule
\multicolumn{3}{@{}l}{\emph{Lower bounds}}\\
$2 - \eps$, for any fixed $\eps > 0$ & \citet{bd} & Hardness assuming $\mathrm{P}\ne\mathrm{NP}$\\
$\Omega(\sqrt n)$ & \citet{bs} & Integrality gap of the configuration LP\\
\bottomrule
\end{tabular*}
\end{table}

% \Cref{tab:prior} summarizes the known bounds for the general problem. An approximation guarantee can be measured in the number of agents or in the number of goods. Since an instance with a fixed number of agents can contain arbitrarily many goods, a guarantee in terms of the goods can be arbitrarily poor in terms of the agents. Before this work, the best deterministic polynomial-time guarantee was $\min\{n,m-n+1\}$ \citep{golovin,bd}. The best randomized polynomial-time guarantees were $O(\sqrt n)$ \citep{chen} and, for every fixed $\eps>0$, $O(m^\eps\log m)$ \citep{cck}. \citet{cck} also observed that an $O(n^\eps)$-approximation in terms of the number of agents can be obtained in quasipolynomial time. In contrast, the best known NP-hardness of approximation is for factors below two \citep{bd}. This leaves a wide gap.

\begin{quote}
\textbf{Research Question:} \emph{How well can Santa Claus be approximated in polynomial time? Can we close the gap between the polynomial approximation factors of known algorithms and the factor-two hardness of approximation?}
\end{quote}

\paragraph{Model.}
% An allocation need not assign every good, since unassigned goods may be distributed arbitrarily without decreasing any utility. 
We use $\OPT$ to denote the optimal value of $\min_i v_i(A_i)$ over all allocations of some given instance. A deterministic algorithm is an $\alpha$-approximation if it always outputs an allocation with $\min_i v_i(A_i)\ge\OPT/\alpha$. Here, $\alpha$ can be a function of the number of agents or the number of goods of the instance.

All logarithms in the paper are base two. We also assume $\OPT > 0$ since this can be verified by a simple matching algorithm.

% Polynomial time means polynomial in $L$. Throughout, $\poly(L)$ denotes a fixed polynomial independent of all accuracy parameters. . We have $\OPT>0$ exactly when some matching on positive entries covers all agents, which a bipartite matching computation tests. When designing the algorithm, we may therefore assume $\OPT>0$, which forces $m\ge n$, and $n\ge2$, since a single agent can receive all goods.

We also study the following generalization, which we call \emph{submodular Santa Claus}. Unless stated otherwise, Santa Claus refers to the additive problem.

\begin{problembox}{Santa Claus (Submodular Valuations)}
\textbf{Input:} $n$ agents, $m$ indivisible goods, and for every agent $i$ a valuation $v_i$ with $v_i(\varnothing)=0$ that is monotone, i.e., $v_i(S)\le v_i(T)$ whenever $S\subseteq T$, and submodular, i.e., $v_i(S\cup\{g\})-v_i(S)\ge v_i(T\cup\{g\})-v_i(T)$ whenever $S\subseteq T$ and $g\notin T$.\par
\textbf{Access:} these functions are accessed via a \emph{value query} which returns $v_i(S)$, a rational number of at most $B$ bits. \par
% A \emph{demand query} at prices $p\in\mathbb{R}^m$ returns a bundle $S$ maximizing $v_i(S)-\sum_{g\in S}p_g$.\par
\textbf{Output:} an allocation $A_1,\ldots,A_n$, that is, pairwise disjoint bundles of goods.\par
\textbf{Goal:} maximize the minimum utility $\min_i v_i(A_i)$.
\end{problembox}

\subsection{Our Results}
Our results narrow this gap from both sides. Our first result is a deterministic algorithm whose accuracy is controlled by an integer parameter $b$. This algorithm applies to the more general problem of submodular Santa Claus.

\begingroup\renewcommand{\poly}{\penalty300\mathrm{poly}}% allow a line break before poly in the long bullets
\begin{restatable}[Deterministic approximation]{theorem}{thmmain}\label{main}
There is a deterministic algorithm that, given a submodular Santa Claus instance through value queries and an integer $b\ge1$, computes an $O(n^{1/b}+\log^3 n)$-approximation using $n^{O(b)}\poly(m)$ value queries and $n^{O(b)}\poly(m,B)$ time, where the polynomials do not depend on $b$. In particular, it gives
\begin{enumerate}
\item an $O_\eps(n^\eps)$-approximation using $n^{O(1/\eps)}\poly(m)$ value queries and $n^{O(1/\eps)}\poly(m,B)$ time for every fixed $0<\eps\le1$, and
\item an $O(\log^3 n)$-approximation using $n^{O(\log n/\log\log n)}\poly(m)$ value queries and $n^{O(\log n/\log\log n)}\poly(m,B)$ time.
\end{enumerate}
For additive valuations given explicitly, the time bounds hold with $\poly(L)$ in place of $\poly(m,B)$.
\end{restatable}
\endgroup

Thus, for every fixed $\eps>0$, the deterministic factor is $O_\eps(n^\eps)$ regardless of $m$. For every fixed $\eps<1/2$, it is smaller than the $O(\sqrt n)$ factor of the randomized algorithm of \citet{chen}. 

The above result also improves on the previous best guarantees for submodular Santa Claus, which were polynomial-time deterministic $\min\{2n-1,m-n+1\}$-approximation \citep{golovin,kp}, polynomial-time randomized $O(\sqrt n)$ \citep{chen} and $O_\eps(m^\eps)$ \citep{bmr} approximations, and quasipolynomial-time randomized polylogarithmic in $m$ approximation \citep{bmr}. In the submodular regime, in addition to computational hardness, there is also information-theoretic barrier: it is known that polynomially many value queries cannot achieve any fixed factor below $e/(e-1)$; this follows from the construction of \citet{msv}, as observed by \citet{dv} and \citet{ckmv}.

We complement this algorithm with hardness results showing that our approximation factors cannot be significantly improved without solving a larger open question in theoretical computer science. 
% \paragraph{Can one polynomial suffice?}

\paragraph{$\mathrm{W[1]}$-hardness.} Our first hardness result shows that we cannot obtain a deterministic polynomial-time $n^{o(1)}$ approximation unless $\mathrm{FPT}=\mathrm{W[1]}$, for all factors $n^{o(1)}$ whose exponent tends to zero at a computable rate. To present this result, we need the following definition.

% The degree of the polynomial bounding the running time in \Cref{main} grows with the accuracy parameter $b$. Can a single polynomial-time algorithm achieve an approximation factor of $n^{o(1)}$? We answer this question negatively, unless $\mathrm{FPT}=\mathrm{W[1]}$, for 

\begin{definition}[Effective subpolynomiality]\label{effective}
A function $\alpha\colon\posint\to[1,\infty)$ is \emph{effectively subpolynomial} if there is a computable $\tau\colon\posint\to\posint$ such that $\alpha(n)\le n^{1/b}$ for all integers $b\ge1$ and $n\ge\tau(b)$.
\end{definition}

By the effective little-oh characterization of \citet{dfgw} applied to $\log\alpha(n)$, this is equivalent to $\alpha(n)\le n^{1/\psi(n)}$ for all sufficiently large $n$, for some computable, nondecreasing, unbounded $\psi\colon\posint\to\posint$. For example, every polylogarithmic factor and the factor $2^{\sqrt{\log n}}$ are effectively subpolynomial.

\begin{restatable}[Parameterized hardness]{theorem}{thmhardness}\label{hardness}
If Santa Claus admits a deterministic polynomial-time approximation with an effectively subpolynomial factor, then $\mathrm{FPT}=\mathrm{W[1]}$.
\end{restatable}

The above result holds even for instances with $m\le2n$ and values in $\{0,1/D,1\}$ for a common power of two $D\le n$. Thus the hardness does not come from instances with many goods per agent, and the approximation factor can equally be measured in $m$ or $L$ (\Cref{sizes}).

The comparison with \Cref{main} is clearest for the following promise problem. For every fixed $b$, distinguishing $\OPT=1$ from $\OPT<n^{-1/b}$ takes polynomial time, yet the problem is $\mathrm{W[1]}$-hard parameterized by $b$ (\Cref{promise}). Hence, unless $\mathrm{FPT}=\mathrm{W[1]}$, the degree of the polynomial must depend on $b$, even if a computable prefactor depending on $b$ is allowed.

\paragraph{Weak ETH Hardness.}
Our next result translates an arbitrary approximation factor into a running time for SAT. We consider CNF-SAT and bounded fan-in Circuit SAT. The size of the SAT instance (denoted by $N$) counts variables, clauses and literal occurrences for formulas, or inputs, gates and wires for circuits. For a function $F\colon\posint\to\mathbb R$, write $F^{-1}(x)=\min\{y\in\posint:y\ge2,\ F(y)\ge x\}$ for its generalized inverse.

\begin{restatable}[Quantitative hardness]{theorem}{thmquant}\label{quant}
There is an absolute constant $C>0$ with the following property. Let $\alpha\colon\posint\to[1,\infty)$ be nondecreasing and polynomially bounded, with $\lceil\log\alpha(n)\rceil$ computable in time polynomial in $n$. Define
\[
 F_\alpha(n)=\sqrt[3]{\frac{(\log n)^4}{\log(2\alpha(n))}}.
\]
A deterministic polynomial-time $\alpha$-approximation for Santa Claus implies a deterministic SAT algorithm running in time $\bigl(F_\alpha^{-1}(CN)\bigr)^{O(1)}$.
\end{restatable}

\Cref{tab:sat} lists the consequences for some specific factors. The exponent hidden in $O(1)$, and hence the constants in \Cref{tab:sat}, may depend on the degrees of the polynomials that bound the running times of the approximation algorithm and of the evaluation of $\lceil\log\alpha(n)\rceil$. For comparison, encoding a formula or circuit of size $N$ as a sparse 3-CNF with one variable per gate and applying the algorithm of \citet{OAI26} gives time $2^{O(N/\sqrt{\log N})}$. The first row of \Cref{tab:sat} would improve the exponent of $\log N$ in the denominator. Each of the remaining rows would save a fixed power of $N$ in the exponent, refuting the Stearns--Hunt hypothesis, which is equivalent to Weak ETH \citep{sh}. \Cref{satproof} translates these bounds to the number of variables of a 3-CNF.

\begin{table}[!htb]
\centering
\caption{Consequences of a deterministic polynomial-time approximation for Santa Claus. Here $\eps>0$ is fixed, with $\eps\le1$ in the second row.}\label{tab:sat}
\small
\renewcommand{\arraystretch}{1.55}
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
\textbf{Approximation factor} & \textbf{Implied SAT running time}\\
\midrule
$n^{O(1/(\log\log n)^{3/2+3\eps})}$ & $2^{O(N/(\log N)^{1/2+\eps})}$ $\ \to\ $ Improvement over the best known bound~\citep{OAI26}\\
$2^{O((\log n)^{1-\eps})}$ & $2^{O(N^{3/(3+\eps)})}$ $\ \to\ $ Weak ETH is false\\
Polylogarithmic & $2^{O(N^{3/4}(\log N)^{1/4})}$\\
Constant & $2^{O(N^{3/4})}$\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Improving the Running Time.}
Even if we keep the guarantee of \Cref{main}, we can ask how far the exponent $O(1/\eps)$ of $n$ in its running time can be reduced. The next theorem shows that, unless $\mathrm{FPT}=\mathrm{W[1]}$, it cannot be made independent of $\eps$.

\begin{restatable}[Dependence on accuracy]{theorem}{thmaccuracy}\label{accuracy}
If, for computable functions $c,g\colon\posint\to\posint$, a single deterministic algorithm computes, given a Santa Claus instance and $1/\eps\in\posint$, a $c(1/\eps)n^\eps$-approximation in time $g(1/\eps)\poly(L)$ for a polynomial independent of $\eps$, then $\mathrm{FPT}=\mathrm{W[1]}$.
\end{restatable}

Requiring a single algorithm for all values of $1/\eps$ is the usual \emph{uniformity} requirement for approximation algorithms~\citep{chkx}. The same reduction also limits smaller improvements of the exponent. With $b=1/\eps$, suppose a single deterministic algorithm computes a $c(b)n^{1/b}$-approximation in time $g(b)n^{p(b)}\poly(L)$, where $c$ is computable, $g$ and $p$ are arbitrary functions, and $p(b)/b^{1/6}\to0$. Then a single deterministic algorithm decides $k$-Clique on graphs $G = (V, E)$ in time $|V|^{o(k)}$ (\Cref{timeproof}).

\paragraph{Applications.}
The reduction behind \Cref{hardness,quant} also applies to two other problems (\Cref{apps}). In makespan minimization on unrelated machines, each job has a processing time on each machine, possibly infinite, and we assign every job to a machine so as to minimize the largest total processing time on any machine. \citet{lst} gave a factor-two approximation. \citet{blmrs} proved a formal connection between this problem and Santa Claus: for instances with at most two nonzero values in Santa Claus and at most two finite processing times in makespan minimization, makespan minimization admits a $(2-1/\alpha)$-approximation if and only if Santa Claus admits an $\alpha$-approximation, for every $\alpha\ge2$. Our hard Santa Claus instances have only two nonzero values, and specializing their two-value reduction to them gives the following.

\begin{restatable}[Unrelated-machine makespan]{theorem}{thmmakespan}\label{makespan}
For every fixed $0<\eps<1$, a deterministic polynomial-time $(2-\eps)$-approximation for unrelated-machine makespan implies both $\mathrm{FPT}=\mathrm{W[1]}$ and a $2^{O(N^{3/4})}$-time algorithm for SAT. This holds even with just two finite processing times and at most three eligible machines per job.
\end{restatable}

Thus, if $\mathrm{FPT}\ne\mathrm{W[1]}$ or Weak ETH holds, the factor two of \citet{lst} is the best constant factor for deterministic polynomial-time algorithms. 

In Directed Steiner Tree, we are given a directed graph with arc costs, a root and a set of terminals, and we seek a cheapest set of arcs containing a path from the root to every terminal. Whether a polylogarithmic approximation is possible in polynomial time is a longstanding open question \citep{cj}.

\begin{restatable}[Directed Steiner Tree]{theorem}{thmdst}\label{dst}
For Directed Steiner Tree on unweighted directed acyclic graphs $G = (V, E)$, the following implications hold for deterministic polynomial-time algorithms.
\begin{enumerate}
\item An effectively subpolynomial approximation in $|V|$ implies $\mathrm{FPT}=\mathrm{W[1]}$.
\item A polylogarithmic approximation in $|V|$ implies a $2^{O(N^{2/3}(\log N)^{1/3})}$-time algorithm for SAT.
\end{enumerate}
\end{restatable}

Both implications also hold if we replace $|V|$ with the number of terminals.

\paragraph{Further results.}
\Cref{individual} studies the utility of each agent under a lottery, a different objective from the minimum utility in a realized allocation. In deterministic polynomial time we compute a lottery under which every agent has expected utility at least $\OPT$ and, for every $0<\eps\le1$, utility at least $\eps\OPT$ with probability greater than $1-\eps$ (\Cref{lottery}).

\paragraph{Discussion.}
It is important to note that our results still do not completely resolve the problem. The ideal best result would be a matching lower bound conditioned on $\mathrm{P} \ne \mathrm{NP}$ as opposed to the $\mathrm{FPT}\ne\mathrm{W[1]}$ condition we use. Under $\mathrm{P}\ne\mathrm{NP}$ alone, the best known hardness factor remains two \citep{bd}. 

This paper represents progress on the Santa Claus problem, and suggests that any reasonable improvement in approximation ratio could be harder than previously imagined. However, nothing is set in stone. It might turn out that $\mathrm{W[1]} = \mathrm{FPT}$, or even Weak ETH may end up being disproved, just like strong ETH was. However, this paper uncovers new connections between Santa Claus and other well-established problems in theoretical computer science, and we hope that it is able to spark a new line of work forging more such connections.

% e hope, however, that this paper is able to spark a new line of work on proving a tight hardness result. 

\subsection{Techniques}
\paragraph{Algorithm.}
We first guess the optimal value and normalize valuations such that this value is $1$. Using this normalization, we label a good as big for an agent if its value is at least $1/\Gamma$ and small if its value is positive but smaller, where $\Gamma=O(n^{1/b}+\log^3 n)$. We say that an agent is \emph{covered} if she receives either one big good or a bundle of small goods worth at least $1/\Gamma$, so covering every agent gives a $\Gamma$-approximation for the guessed value. Covering agents with big goods alone is a bipartite matching problem, and a matching grows along alternating paths: an uncovered agent takes a big good from its current owner, who takes another big good from its owner, and so on, until the path reaches a good that nobody holds. The difficulty is that such a path may instead end at an owner who has no other big good to take. In the approach of \citet{cck}, such an owner can give up her big good in exchange for a bundle of small goods. Taking these small goods may displace other owners, who must be compensated in turn, so the successive displacements form a tree (\Cref{fig:exchange}). \citet{cck} find such paths, switching to small goods at most $h$ times, by solving a multicommodity flow linear program of size $m^{O(h)}$, decomposing the flow into paths and rounding randomly.

Our algorithm maintains a matching of agents to big goods and disjoint bundles of small goods, and covers at least a quarter of the remaining agents in each of $O(\log n)$ rounds. When the matching cannot be augmented along disjoint paths for at least half of the uncovered agents, we use these exchanges. We represent the successive displacements by a tree of depth $h=\min\{b,O(\log n)\}$ and find a fractional version of the tree with a linear program with $n^{O(h)}\poly(m)$ variables, following the recursive linear programs of \citet{bmr}. A witness allocation shows that the program is feasible once $(\Gamma/2)^h>n$, which is where the term $n^{1/b}$ comes from. Intuitively, each small good is worth less than $1/\Gamma$, so in an optimal allocation the tree of displacements branches quickly, and there are only $n$ agents. For submodular valuations, the sum of the singleton values can greatly overestimate the value of a bundle, so the program has a constraint for every candidate bundle. As we round, we credit each chosen good with its marginal value given the goods already chosen. If the fractional solution cannot supply enough marginal value, the current bundle gives a violated constraint, which we return to the ellipsoid method. Unlike \citet{cck}, we round the tree deterministically: we monitor the load on each of the at most $2n$ matched goods and their owners. There can be arbitrarily many unmatched goods, so for them we bound only the total value lost by discarding paths that end at congested goods. This avoids a union bound over all goods, so the factor depends on $n$ alone.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>={Stealth[length=2mm]},
 panel/.style={draw=black!30,rounded corners=3pt,fill=black!2},
 ttl/.style={font=\small\bfseries,text=black!85},
 txt/.style={font=\scriptsize,text=black!80,align=center,execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000}},
 flow/.style={->,very thick,black!55},
 flab/.style={font=\scriptsize,text=black!75},
 ord/.style={circle,draw=scagent,thick,fill=scagent!8,minimum size=5mm,inner sep=0pt},
 gate/.style={diamond,draw=scgate,thick,fill=scgate!10,minimum size=6.4mm,inner sep=0pt},
 term/.style={rectangle,draw=scgood,thick,fill=scgood!12,minimum size=4.6mm,inner sep=0pt},
 arc/.style={->,thick,black!65},
 entry/.style={rectangle,draw=scgate!60,fill=white,minimum width=7mm,minimum height=2.6mm,inner sep=0pt},
 chosen/.style={entry,draw=scgate,fill=scgate!35}]
\draw[panel] (0,0) rectangle (3.2,-3.1);
\draw[panel] (4.4,0) rectangle (8.8,-3.1);
\draw[panel] (10.0,0) rectangle (16.0,-3.1);
\draw[panel] (0,-4.1) rectangle (3.2,-8.2);
\draw[panel] (4.4,-4.1) rectangle (16.0,-8.2);
\node[ttl,anchor=north] at (1.6,-0.15) {Source problem};
\node[txt,font=\footnotesize,text width=2.8cm] at (1.6,-1.65) {e.g., SAT,\\ $k$-Clique,\\ $k$-list XOR};
\node[ttl,anchor=north] at (6.6,-0.15) {Lists};
\foreach \c/\x/\k in {1/5.2/2,2/6.6/1,3/8.0/3}{
 \node[flab] at (\x,-0.85) {list $\c$};
 \foreach \r in {1,...,3}{
  \ifnum\r=\k\relax \node[chosen] (L\c) at (\x,{-0.95-0.36*\r}) {};
  \else \node[entry] at (\x,{-0.95-0.36*\r}) {};\fi}}
\draw[dashed,thick,scgate] (L1.east)--(L2.west) (L2.east)--(L3.west);
\node[txt] at (6.6,-2.7) {one choice per list, subject to\\ consistency constraints};
\node[ttl,anchor=north] at (13.0,-0.15) {Matrix encoding};
\foreach \g/\x in {1/11.15,2/12.45,3/13.75}{
 \begin{scope}[shift={(\x,-1.63)}]
 \draw[black!50] (0,0) grid[step=0.25] (0.75,0.75);
 \end{scope}
 \node[flab] at (\x+0.375,-1.87) {$X_{\g}$};}
\foreach \x/\y in {11.15/0.5,11.4/0.25,12.45/0.25,12.95/0,13.75/0.5,14.25/0}{
 \fill[scagent!30] (\x,{-1.63+\y}) rectangle ++(0.25,0.25);}
\foreach \g/\x in {1/11.15,2/12.45,3/13.75}{
 \begin{scope}[shift={(\x,-1.63)}]
 \draw[black!50] (0,0) grid[step=0.25] (0.75,0.75);
 \end{scope}}
\node[font=\small] at (12.175,-1.255) {$+$};
\node[font=\small] at (13.475,-1.255) {$+$};
\node[font=\small] at (14.85,-1.255) {$=0$};
\node[txt] at (13.0,-2.6) {a selection is consistent exactly when the\\ chosen matrices sum to zero; entries lie in\\ a multiplicative code \citep{www}};
\node[ttl,anchor=north east] at (15.85,-4.2) {Santa Claus instance};
\node[ord,fill=red!12,draw=red!60!black] (r) at (5.1,-5.85) {};
\node[gate] (g) at (6.7,-5.85) {};
\node[ord] (x) at (8.3,-5.85) {};
\node[ord] (s1) at (9.9,-5.4) {};
\node[ord] (s2) at (9.9,-5.85) {};
\node[ord] (s3) at (9.9,-6.3) {};
\node[flab] (dots) at (11.4,-5.85) {$\cdots$};
\node[gate] (qg) at (12.9,-5.85) {};
\node[term] (t) at (14.8,-5.85) {};
\draw[arc] (r)--(g); \draw[arc] (g)--(x);
\draw[arc] (x)--(s1); \draw[arc] (x)--(s2); \draw[arc] (x)--(s3);
\draw[arc] (s2)--(dots); \draw[arc] (dots)--(qg); \draw[arc] (qg)--node[flab,above,align=center]{claims summing\\ to zero} (t);
\draw[decorate,decoration={brace,amplitude=3pt},thick,black!55] (6.35,-5.05)--(10.2,-5.05) node[midway,above=3pt,flab] {stage $i$, repeated for each list $i$};
\node[txt,text width=1.6cm,anchor=north] at (5.1,-6.6) {root};
\node[txt,text width=1.6cm,anchor=north] at (6.7,-6.6) {gate selects an entry $X$ of list $i$};
\node[txt,text width=1.6cm,anchor=north] at (8.3,-6.6) {agent for $X$ has one good per seed $z$};
\node[txt,text width=1.6cm,anchor=north] at (9.9,-6.6) {owners record $(z,Xz)$ but not $X$};
\node[txt,text width=1.4cm,anchor=north] at (11.4,-6.6) {queries after the last list};
\node[txt,text width=1.2cm,anchor=north] at (12.9,-6.6) {query gate};
\node[txt,text width=2.2cm,anchor=north] at (14.8,-6.6) {terminal good named by records and claims};
\node[ttl,anchor=north] at (1.6,-4.25) {Gap instance};
\node[txt,font=\footnotesize,text width=2.9cm] at (1.6,-6.1) {yes instance:\\ \mbox{$\OPT=1$}\\[6pt] no instance:\\ \mbox{$\OPT<1/A$}};
\draw[flow] (3.25,-1.55)--node[flab,above]{group} (4.35,-1.55);
\draw[flow] (8.85,-1.55)--node[flab,above]{encode} (9.95,-1.55);
\draw[flow] (13.0,-3.15)--node[flab,right]{build} (13.0,-4.05);
\draw[flow] (4.35,-5.85)--node[flab,above,align=center]{count\\ terminals} (3.25,-5.85);
\end{tikzpicture}
\caption[Our hardness reduction]{Our hardness reduction. A source problem becomes lists of choices subject to consistency constraints (\Cref{sources}). Each choice is encoded by a matrix with entries in a multiplicative code, so that a selection is consistent exactly when the chosen matrices sum to zero (\Cref{pack}). In the Santa Claus instance, a gate at stage $i$ selects an entry $X$ of list $i$ by taking the good of the agent for $X$. This agent has one outgoing good for each seed $z$, and the owner of that good records $z$ and $Xz$ but not $X$. After the last list, a query gate can take a terminal good whose name is computed from the records and from claimed answers to a query that sum to zero. Counting the terminal goods that an allocation can reach yields the gap (\Cref{sound}).}\label{fig:pipeline}
\end{figure}

\paragraph{Hardness.}
Our reductions start from problems in which one choice must be selected from each of several lists subject to consistency constraints. For example, with SAT, we express the formula by constant-size constraints and divide them into groups, and a choice is a satisfying assignment of the variables of one group. From such a problem we build a Santa Claus instance whose optimal value is one if a consistent selection exists and less than $1/A$ otherwise, for a large $A$ (\Cref{fig:pipeline}). Every agent except one, the \emph{root}, owns a good that she values at one. Every agent also values goods owned by others or goods owned by nobody, called \emph{terminal goods}: an \emph{ordinary} agent values $D$ such goods at $1/D$ each, and a \emph{gate} values each of several such goods at one. Consider an allocation with minimum utility at least $1/A$. The root owns no good, so it must take goods owned by others. Every agent who loses her own good must in turn take at least $D/A$ of the goods she values if she is ordinary, or one if she is a gate, displacing their owners, if any, and so on. As in our algorithm, these successive displacements form a tree. The tree passes through one stage per list. At stage $i$, each displaced gate takes the good of one agent among several, one for each entry of list $i$, and thereby selects that entry. Different branches of the tree may therefore make different choices for the same list.

The difficulty is to detect such inconsistencies while keeping the instance small. We encode each choice by a matrix with entries in a multiplicative code, constructed by \citet{www} from the tower of function fields of \citet{gs} and the basis algorithm of \citet{shum}: coordinatewise products of three of its codewords lie in a second code of large distance. An agent selected by a gate has $D$ outgoing goods, one for each \emph{seed}, and the owner of each records the seed and its image under the chosen matrix, but not the matrix itself. After the last list, the tree branches further over \emph{queries}, which ask for bilinear evaluations of the chosen matrices. Thus we ask for a claim about the matrices only after all choices have been made (\Cref{fig:network}). At the end of each branch, a gate can take a terminal good whose name is computed from the query, the records along the branch and claimed answers, one per list, that sum to zero. A truthful claim permutes the seeds, whereas a false claim maps many seeds to the same output. These outputs name the terminal goods. If a consistent selection exists, all branches follow it and use truthful claims, so every terminal good is reached exactly once and every agent gets value one. To bound the number of reachable terminals otherwise, we charge each terminal reached with truthful claims to the end of its branch, and every other terminal to the choice at the first list whose claim is false. Truthful answers about inconsistent choices sum to zero for only a few queries, and a false claim has few outputs, so each end and each choice receives few terminals. Since the leaves of the tree are distinct terminal goods, a tree with the branching required by minimum utility $1/A$ would have more leaves than this count allows. The same count bounds the cost of a directed Steiner tree. Up to a point, dividing the choices into more groups shrinks the instance at the price of a smaller gap, and optimizing the number of groups gives the running times in \Cref{quant} and in the discussion after \Cref{accuracy}.

\subsection{Related Work}
\paragraph{Approximation algorithms.}
\citet{bd} gave the first nontrivial approximation, with factor $m-n+1$, and report that Markakis and Saberi obtained a linear-factor approximation independently. \citet{golovin} gave a deterministic $n$-approximation by rounding a linear program, and \citet{kp} gave a $(2n-1)$-approximation for subadditive valuations. \citet{bs} introduced the configuration linear program, which has integrality gap $\Omega(\sqrt n)$. \citet{as} gave an $O(\sqrt n\log^3 n)$-approximation by rounding it, \citet{ss} improved the factor to $O(\sqrt{n\log n})$, and \citet{chen} recently gave a randomized $O(\sqrt n)$-approximation, even for subadditive valuations accessed through demand queries. \citet{cck} gave, for every fixed $\eps>0$, a randomized polynomial-time $O_\eps(m^\eps\log m)$-approximation, and the first polylogarithmic factor, $O(\log^{10}m)$, in quasipolynomial time. Independently, \citet{bcg} obtained similar guarantees for special cases, including the MaxMinDegree arborescence problem.

\paragraph{Restricted Santa Claus.}
In the restricted version, each good has the same value for every agent who values it positively. \citet{bs} gave an $O(\log\log n/\log\log\log n)$-approximation, \citet{feige} proved that the configuration linear program has constant integrality gap, and \citet{hss} made this argument constructive, giving a randomized constant-factor approximation. \citet{aks} later gave a combinatorial constant-factor approximation.

\paragraph{Online Santa Claus.}
In the online version, goods arrive one at a time and each must be allocated when it arrives. With values normalized to $[0,1]$, \citet{ks22} determine the asymptotic competitive ratios for adversarial and i.i.d.\ arrivals; for adversarial arrivals, the best possible asymptotic competitive ratio is essentially $1/n$. \citet{hkps} show that for random arrival order and values at most one, a competitive ratio of $1-\eps$ is achievable when the optimal allocation gives every agent value $\Omega(\log n/\eps^2)$, and that this is almost tight.

\paragraph{Submodular valuations.}
\citet{ghim} gave an approximation for submodular valuations whose factor is polynomial in the input size. With value queries, \citet{bmr} extended the guarantees of \citet{cck} to monotone submodular valuations, and \citet{chen} gave an $O(\sqrt n)$-approximation, both by randomized algorithms. For every fixed $\eps,\eps'>0$, \citet{ckmv} gave a randomized polynomial-time algorithm that achieves minimum utility at least $(1-1/e-\eps-\eps')\OPT$ when every good is worth at most $\eps\OPT$ to every agent.

\paragraph{Welfare maximization.}
Santa Claus maximizes the egalitarian welfare, one of several welfare functions studied in fair division \citep{moulin}. With additive valuations, the utilitarian welfare, the sum of the utilities, is maximized by giving each good to an agent who values it most. The Nash social welfare, the geometric mean of the utilities, has received significant attention. Approximating it within any factor smaller than $\sqrt[3]{81/65}\approx1.076$ is NP-hard \citep{vis26b}. \citet{cg} gave the first constant-factor approximation, \citet{bkv} gave a $1.45$-approximation, and \citet{vis26} recently gave an $(e^{1/e}-c)$-approximation for a constant $c>0$, where $e^{1/e}\approx1.445$.

\paragraph{Leximin.}
The leximin criterion, known as max-min fairness in networking, refines the egalitarian objective: it maximizes the minimum utility, then the second smallest utility, and so on \citep{moulin,np08}. Computing a leximin allocation of indivisible goods is NP-hard, because a leximin allocation is in particular an optimal Santa Claus allocation \citep{bd}. For divisible goods with additive valuations, the attainable utility vectors form a polytope, and a leximin allocation can be computed in polynomial time by solving a sequence of linear programs \citep{np08}. Leximin over divisible resources, or over lotteries, which play the role of divisibility, has real-world applications, including the allocation of unused classrooms in public schools to charter schools \citep{kps}, the selection of citizens' assemblies \citep{fgghp} and, through dominant resource fairness, a generalization of max-min fairness to multiple resource types, the sharing of computing clusters \citep{drf}.

\paragraph{Algorithmic techniques.}
Our algorithm combines the exchanges of \citet{cck} with the recursive linear programs of \citet{bmr} for the submodular Santa Claus problem. Linear programs on unfolded trees with capacity constraints conditional on a node, rounded recursively, were used earlier by \citet{bcg} for MaxMinDegree arborescences.

\paragraph{Hardness of approximation.}
\citet{bd} showed that approximating Santa Claus within any factor smaller than two is NP-hard, and report that Markakis and Saberi obtained this result independently. Whether some fixed factor greater than two is NP-hard for additive valuations remains open. Our gaps are much larger, but our reductions do not run in polynomial time, and we bound their running times explicitly. \citet{blmrs} relate Santa Claus to makespan minimization on unrelated machines, and we specialize their two-value reduction in \Cref{makespan}.

\section{A Deterministic Approximation Algorithm}\label{alg}
We prove \Cref{main}. We try successive doublings of a target obtained by matching, as detailed at the end of this section. Fix a target $T>0$ and set $f_i(S)=\min\{1,v_i(S)/T\}$. These functions remain monotone and submodular. We may assume $m\ge n\ge2$, since otherwise the problem is immediate. If the normalized optimum is at least one, we construct an allocation of minimum utility at least $1/\Gamma$ for an integer $\Gamma$ chosen below. A good is \emph{big} for an agent if its value is at least $\delta=1/\Gamma$ and \emph{small} if its value is positive and less than $\delta$. The same good can be big for one agent and small for another. A pair $(i,g)$ is a big edge if $g$ is big for $i$.

The algorithm proceeds in rounds. It maintains a matching of agents to big goods and a collection of disjoint bundles of small goods, each worth more than $\delta$ to its recipient. In each round, either an augmentation of the matching or an exchange (\Cref{exchange}) covers at least a quarter of the remaining agents. \Cref{tree} gives a linear relaxation for a fractional tree of exchanges. Given a candidate solution, \Cref{round} either rounds it deterministically or finds a violated inequality.

Write $f(g\mid S)=f(S\cup\{g\})-f(S)$. Order the goods of a bundle $S$ and give each good weight equal to its marginal value when added to its predecessors. These \emph{supporting weights} sum to $f(S)$. For any $D\subseteq S$, the weights of the goods in $D$ sum to at most $f(D)$, by diminishing returns.

\subsection{Parameters and the invariant}
The depth $h$ limits the number of successive agents who can switch from a single good to a bundle of small goods along a path. Given the accuracy parameter $b$, put $\ell=\lceil\log(2n)\rceil$ and $h=\min\{b,\ell\}$. We use at most $t_{\max}=4\ell$ rounds. Set
\[
 \kappa=256(2\ell+h+10),\qquad
 \Gamma=\max\{4\lceil n^{1/h}\rceil,\,2^{16}\kappa t_{\max}^2\}.
\]
We use $\kappa$ to bound the load created by the exchanges. The choice of $\Gamma$ ensures both $(\Gamma/2)^h>n$ and enough slack for the losses due to rounding over $t_{\max}$ rounds. Since $n^{1/h}\le\max\{2,n^{1/b}\}$ and $\kappa t_{\max}^2=O(\log^3n)$, we have $\Gamma=O(n^{1/b}+\log^3n)$.

If $\Gamma\ge m$, any bundle worth one contains a big good by subadditivity. A matching then either gives each agent a big good or certifies that the target is unattainable. Henceforth $\Gamma<m$. We will use the constant $\sigma=1/512$.

Start with a maximum matching of big edges. At the start of a round, the agents are partitioned into three sets: the owners $\mathcal B$ of the current matching $\mathcal M$, who hold one matched big good each; the agents $\mathcal S$ holding disjoint small bundles outside $\mathcal M$; and the uncovered agents $\mathcal R$. Initially $\mathcal S$ is empty. A good outside $\mathcal M$ is called \emph{free}, even when it belongs to an old small bundle, that is, a bundle formed in an earlier round. We maintain that every old small bundle is worth more than $\delta$ to its recipient.

\subsection{One round}
Stop if $\mathcal R$ is empty. Put $\nu=\lceil |\mathcal R|/2\rceil$. An \emph{initial path} starts at an uncovered agent and alternates between taking a good that is big for the current agent and visiting the owner of that good in $\mathcal M$. It can end at an agent, including its starting agent, or at a free good. Use unit vertex capacities. If $\nu$ vertex-disjoint initial paths to free goods exist, find them by maximum flow and augment $\mathcal M$ along them. Release the remaining bundle of each old small recipient losing at least two goods, and return that agent to $\mathcal R$. At most $\nu/2$ agents return, since each path takes only one free good. Every surviving old bundle loses at most one good, and hence less than $\delta$ in utility by submodularity.

Otherwise, we use exchanges, illustrated in \Cref{fig:exchange}. Each agent has a separate \emph{starting copy}. A path from a starting copy first takes a good that is small for the agent and thereafter follows the same rules as an initial path. We call this a \emph{small path}. The starting copies have no capacity constraint. The initial paths and the paths from starting copies use the same good and owner vertices. The \emph{load} at a vertex is the total flow through it, and the load at an owner equals the load at her matched good.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>={Stealth[length=2mm]},
 agent/.style={circle,draw=scagent,thick,fill=scagent!8,minimum size=6.4mm,inner sep=0pt,font=\small},
 good/.style={rectangle,draw=scgood,thick,fill=scgood!10,minimum size=5mm,inner sep=0pt,font=\small},
 free/.style={rectangle,draw=scfree,thick,dashed,fill=white,minimum size=5mm,inner sep=0pt,font=\small},
 big/.style={->,very thick,scgood},
 small/.style={->,thick,scagent,dashed},
 own/.style={->,thin,black!60},
 lab/.style={font=\footnotesize,text=black!75}]
\node[lab,anchor=west] at (-0.35,0.62) {initial path};
\node[agent,fill=red!12,draw=red!60!black] (r) at (0,0) {$r$};
\node[good] (g1) at (1.25,0) {};
\node[agent] (b1) at (2.5,0) {$a$};
\node[good] (g2) at (3.75,0) {};
\node[agent,fill=scagent!25] (b2) at (5,0) {$a'$};
\draw[big] (r)--(g1); \draw[own] (g1)--(b1); \draw[big] (b1)--(g2); \draw[own] (g2)--(b2);
\node[lab,anchor=west] at (5.4,0) {ends at an agent};
\node[lab,anchor=west] at (-0.35,-0.88) {path from a starting copy};
\node[agent,dashed] (u) at (0,-1.5) {$u$};
\node[good] (s1) at (1.25,-1.5) {};
\node[agent] (b3) at (2.5,-1.5) {$a''$};
\node[free] (f) at (3.75,-1.5) {};
\draw[small] (u)--(s1); \draw[own] (s1)--(b3); \draw[big] (b3)--(f);
\node[lab,anchor=west] at (4.1,-1.5) {ends at a free good};
\node[lab,anchor=west] at (-0.35,-2.35) {\tikz[baseline=-.6ex]{\draw[->,very thick,scgood,>={Stealth[length=2mm]}](0,0)--(.45,0);} big good\quad \tikz[baseline=-.6ex]{\draw[->,thick,scagent,dashed,>={Stealth[length=2mm]}](0,0)--(.45,0);} small good\quad \tikz[baseline=-.6ex]{\draw[->,thin,black!60,>={Stealth[length=2mm]}](0,0)--(.45,0);} to its owner in $\mathcal M$};
\begin{scope}[xshift=10.6cm,yshift=.45cm,level distance=8.5mm,
 every node/.style={circle,draw=scagent,thick,fill=scagent!8,minimum size=4.2mm,inner sep=0pt,font=\scriptsize},
 level 1/.style={sibling distance=15mm},level 2/.style={sibling distance=5.2mm}]
\node[fill=red!12,draw=red!60!black] {$o$}
 child {node[fill=scagent!25] {} child {node {}} child {node {}} child {node {}}}
 child {node[fill=scagent!25] {} child {node {}} child {node {}}}
 child {node[fill=scagent!25] {} child {node {}} child {node {}} child {node {}}};
\draw[decorate,decoration={brace,amplitude=3pt},thick,black!60] (2.45,-0.65) -- (2.45,-1.85) node[midway,right=4pt,draw=none,fill=none,rectangle,font=\footnotesize,text=black!75] {depth $\le h$};
\node[draw=none,fill=none,rectangle,font=\footnotesize,text=black!75] at (0,-2.8) {tree of exchanges};
\end{scope}
\end{tikzpicture}
\caption{Left: an initial path from an uncovered agent $r$ that ends at the agent $a'$, and a path from the starting copy of an agent $u$ that ends at a free good. Circles are agents and squares are goods. Every owner in the interior of a path gives up her matched good, or the fraction of it that the path carries, and receives the same fraction of the next good on the path. Right: the root $o$ is artificial, and the endpoints of the initial paths, such as $a'$, are its children. Each nonroot node represents an agent who switches to small goods along paths from her starting copy, and the agents at which these paths end are its children.}\label{fig:exchange}
\end{figure}

\begin{lemma}[Exchange]\label{exchange}
If $T\le\OPT$ and the augmentation fails, we can deterministically find the following in time $n^{O(h)}\poly(m,B)$.
\begin{enumerate}
\item There are $\nu$ disjoint initial paths ending at agents, with endpoint set $\mathcal E$.
\item There is a set $\mathcal E\subseteq\mathcal X\subseteq\mathcal B\cup\mathcal R$ with $\mathcal X\cap\mathcal R=\mathcal E\cap\mathcal R$. From the starting copy of every $i\in\mathcal X$ there are small paths ending at free goods or owners in $\mathcal X$. Their first goods form a set worth at least $\sigma/2$ to $i$.
\end{enumerate}
The combined load of the small paths at every good and owner is at most $\kappa$. A target above $\OPT$ may instead be rejected.
\end{lemma}

We first show how to use the exchange. We prove \Cref{exchange} in \Cref{tree,round,time}.

\paragraph{Using the exchange.}
In round $t$, route half a unit along each initial path and $1/(2\kappa t)$ along each small path. Retain a fraction $(t-1)/t$ of every old small bundle. Each matched good has path load at most $1/2+1/(2t)$. Free goods have path load at most $1/(2t)$, leaving room for the retained fractions.

Assign each step into a good fractionally to the preceding agent. Leave the unused fraction of every matched good with its owner and identify starting copies with their agents. Every owner outside $\mathcal X$ receives exactly one unit of big assignments, since every path entering her continues. Discard big assignments to $\mathcal X$. Each $i\in\mathcal X$ receives at least $1/(2\kappa t)$ of every first good of her paths. Give these goods supporting weights for her set of first goods. Her fractional weighted utility is at least $\sigma/(4\kappa t)$. Use fresh supporting weights on each old bundle as well. All these weights are at most $\delta$.

Let $\nu_0=|\mathcal X\cap\mathcal R|$. The uncovered agents outside $\mathcal X$ have a total big assignment of $(\nu-\nu_0)/2$, with at most one unit each. Indeed, an initial path ending in $\mathcal R$ must be trivial, since an uncovered agent has no matched good.

Use one matching slot for each big recipient. For each small recipient, sort her fractions by decreasing supporting weight, split at unit boundaries, and drop the last slot if incomplete. By bipartite matching integrality we can fill every full small slot, every slot of $\mathcal B\setminus\mathcal X$, and at least $(\nu-\nu_0)/2$ slots of $\mathcal R\setminus\mathcal X$. Maximize the last count subject to the mandatory slots. As in the slot construction of \citet{st}, the good in each full slot has weight at least the fractional weight of the next slot, including a possible incomplete slot. Thus the total loss for a small recipient is at most the weight of her first fractional slot, at most $\delta$. The integral bundle has true value at least its supporting weight.

After round $t$, every small bundle has value at least
\[
 \Delta_t=\frac{\sigma}{4\kappa t}-t\delta>\delta\qquad(1\le t\le t_{\max}).
\]
For an old bundle use $((t-1)/t)\Delta_{t-1}-\delta\ge\Delta_t$ for $t>1$. The augmentation case also preserves this invariant. At least $\nu_0+(\nu-\nu_0)/2\ge\nu/2$ uncovered agents become covered in an exchange. In either case at most $3|\mathcal R|/4$ remain, so $t_{\max}$ rounds suffice.

\subsection{A fractional tree of exchanges}\label{tree}
We begin the proof of \Cref{exchange}. Use a root $o$ of mass $x_o=1$ and nodes $u$ indexed by sequences of agents of lengths $1,\ldots,h$. The first label is in $\mathcal B\cup\mathcal R$, and subsequent labels are in $\mathcal B$. A node represents the possibility that its last agent switches to small goods after the preceding agents. Denote the mass of $u$ by $x_u$.

\paragraph{Flow constraints.}
The root sends $\nu$ units of initial flow from $\mathcal R$ to agents, with unit vertex capacities. Every nonroot node $u$ sends small-path flow from the starting copy of its last agent. At depth $h$ all such flow must end at free goods. For every node $u$ the mass $x_{ui}$ of child $ui$ equals the amount of its flow ending at agent $i$. Use separate networks with split vertices and a terminal arc for each allowed endpoint. All flows and masses are nonnegative.

For every node $u$, including the root, impose both of the following constraints.
\begin{enumerate}
\item The total load on each good from the flows originating in the subtree of $u$ is at most $x_u$. This includes the flow sent by $u$ and excludes the flow that ends there.
\item The sum of the masses of nonroot nodes in this subtree is at most $n x_u$.
\end{enumerate}
Use only arcs belonging to the networks described above, with no incoming arcs at starting copies and no outgoing arcs at free goods. The variables are arc flows, so no enumeration of paths is required. We can discard circulations before using the solution. This preserves the terminal amounts and the first-edge flows, since starting copies have no incoming arcs.

\paragraph{Local budgets.}
At a nonroot node $u$ write $f$ for its agent's normalized valuation and $\mathcal G$ for her small goods. Let $y_{ug}$ be the flow on the first edge to $g$. Introduce variables
\[
 0\le a_{ug}\le\delta y_{ug},\qquad \sum_{g\in\mathcal G}a_{ug}\le x_u .
\]
For a nonnegative number $z$ write $\overline z=\lceil64mz\rceil/(64m)$. For every $S,J\subseteq\mathcal G$ impose
\begin{equation}\label{cut}
 x_u\overline{f(S)}
 +\sum_{g\in J}y_{ug}\overline{f(g\mid S)}
 +\sum_{g\in\mathcal G\setminus J}a_{ug}
 \ \ge\ x_u/2 .
\end{equation}
Rounding coefficients upward ensures short descriptions independent of oracle precision. The relaxation has exponentially many inequalities, but for a fixed $S$ we can find the smallest left side by taking the cheaper term for each good. We will test only the sets $S$ encountered by the rounding algorithm.

\begin{lemma}[Feasibility]\label{feasible}
If $T\le\OPT$ and the initial augmentation fails, the relaxation is feasible.
\end{lemma}
\begin{proof}
Take a witness allocation giving each agent value one after normalization. Remove goods of zero singleton value and trim any bundle containing a big good to one such good. Follow the witness starting at the agents of $\mathcal R$, relative to $\mathcal M$. At an agent assigned a big good, follow that good to its owner or stop if it is free. At an agent assigned a small bundle, branch once for every good in that bundle. Each matched owner has at most one incoming edge because her matched good is assigned at most once. Thus no cycle is reachable from an unmatched agent. The reachable graph is a forest, and compressing stretches of big assignments gives the paths defined above. Fewer than $\nu$ initial paths end at free goods, so we may retain $\nu$ ending at small recipients.

Call a small recipient viable with $j$ levels left if the set of first goods on her paths to free goods or to children viable with $j-1$ levels has value at least $1/2$. No recipient is viable at zero. Failure at a positive depth means that the excluded goods account for an increase greater than $1/2$ in value. Each contributes less than $\delta$, so there are more than $\Gamma/2$ distinct nonviable children. Failure at depth $h$ would produce more than $(\Gamma/2)^h>n$ distinct descendants at distance $h$.

At each viable recipient keep eligible paths whose first goods form a set $D$ of value at least $1/2$ and recurse at their endpoints that are agents. Use mass one for each retained node and one unit on each retained path. Disjointness and the bound of $n$ on the number of small recipients give both subtree constraints. Assign supporting weights of $D$ to $a_{ug}$, with zero elsewhere. Their sum is at most one. For all $S,J$,
\[
 \frac12\le \sum_{g\in D}a_{ug}
 \le f(D\cap J)+\sum_{g\in D\setminus J}a_{ug}
 \le f(S)+\sum_{g\in D\cap J} f(g\mid S)+\sum_{g\in D\setminus J}a_{ug}.
\]
The last inequality uses monotonicity and diminishing returns. This proves \Cref{cut} even before rounding upward. Unused nodes have zero variables.
\end{proof}

\subsection{Rounding a candidate or finding a cut}\label{round}
Suppose a rational candidate satisfies the explicit constraints other than \Cref{cut}. We give a deterministic procedure that returns either the exchange or a specific violated inequality. All expectations below concern distributions of possible next steps. We will evaluate upper bounds on these expectations and always take a deterministic step.

\subsubsection{One local choice}
Discard zero-mass subtrees. At each remaining nonroot node $u$, decompose its flow into simple paths and divide the path amounts by $x_u$. Denote these normalized amounts by $\lambda_P$. Their sum is at most $m$, by the load bounds on first goods. If $P$ starts with good $g$, write
\[
 c_P=a_{ug}/y_{ug}.
\]
Only paths of positive flow are used. Thus $0\le c_P\le\delta$ and $\sum_P\lambda_P c_P\le1$. Write $v(P)$ for the child corresponding to the endpoint of $P$ if the path ends at an owner. If it ends free, all quantities indexed by $v(P)$ below are zero.

We activate at most one node for each agent. Initially the activated nodes will be the endpoints of disjoint initial paths, chosen in \Cref{initial}. Each activated node gets $m$ attempts to obtain first goods. A choice of a path records that path, adds its first good to the local set $S$ and activates the child $v(P)$ if it exists and its label has never been activated. If the label has already been activated, the path is still recorded. The agent at its endpoint already has her own obligation to obtain a small bundle. Process one node at a time, starting with $S=\varnothing$ and stopping as soon as $f(S)\ge\sigma$.

\begin{lemma}[One attempt]\label{attempt}
At a node $u$ with $f(S)<\sigma$ we can either exhibit a violated cut or compute a distribution on one path or a blank choice. If $d_P=f(g\mid S)$ for the first good $g$ of $P$, the probabilities $p_P$ satisfy
\[
 p_P\le\frac{\lambda_P}{16m},\qquad
 p_Pd_P\le\frac{\lambda_Pc_P}{16m},\qquad
 \sum_P p_Pd_P\ge\frac1{64m}.
\]
\end{lemma}
\begin{proof}
Test \Cref{cut} with $J$ minimizing the left side. If it passes, divide by $x_u$. Replacing the rounded quantities by their actual values loses at most $(1+\sum_P\lambda_P)/(64m)$. Consequently
\[
 \sum_P\lambda_P\min\{c_P,d_P\}
 \ge \frac12-f(S)-\frac{m+1}{64m} \ge \frac14 .
\]
Here all paths with the same first good have the same $c_P$ and $d_P$. For $d_P>0$ put
\[
 p_P=\frac{\lambda_P}{16m}\min\{1,c_P/d_P\}.
\]
Use probability zero for $d_P=0$ and put the remaining probability on the blank choice. The three inequalities follow immediately.
\end{proof}

The second inequality pays for a future deletion. The third supplies enough progress. Crucially, the set $S$ gains the full marginal $d_P$ whenever we take $P$. The actual gains in their order of selection are therefore supporting weights for the realized set. A good with zero marginal is never selected.

\subsubsection{Accounting for congestion}
We monitor a good's load whenever a path visits it, including the last step. For a path $P$ and a good $g$, put
\[
 I_{Pg}=\one\{P\text{ visits }g\},\qquad
 J_{Pg}=\one\{P\text{ ends at the free good }g\}.
\]
For every nonroot node and good, compute two quantities from the bottom up,
\begin{align*}
 U_{ug}&=\sum_P\lambda_P\big(I_{Pg}+U_{v(P)g}\big),\\
 W_{ug}&=\sum_P\lambda_P\big(c_P J_{Pg}+W_{v(P)g}\big).
\end{align*}
The first is the normalized subtree load. The second bounds the budget of paths that might be deleted because they end at $g$. Indeed, the total normalized flow to child $v$ is $x_v/x_u$. Hence these recurrences simply sum the corresponding unnormalized quantities over the subtree and divide by $x_u$. If $\mathcal D$ denotes the positive-mass depth-one nodes, the explicit constraints imply
\begin{equation}\label{rootbounds}
 U_{ug}\le1,\qquad
 \sum_{u\in\mathcal D}x_u U_{ug}\le1,\qquad
 \sum_{u\in\mathcal D}x_u\sum_g W_{ug}\le n.
\end{equation}
For the last inequality each node contributes at most its mass in budgets. Initial paths are excluded from these counts.

At any time let $N_g$ count the recorded small paths visiting $g$. For a free good $g$ let $Z_g$ be the sum of the realized first-good marginals of recorded paths ending at $g$. Set $Z_g=0$ on matched goods. Let $s_u$ count remaining attempts at each activated node, initially $m$ and set to zero when that node finishes. Define
\begin{align}
 \Phi_g&=2^{N_g}\prod_u(1+U_{ug}/m)^{s_u}
 \left[\one\{g\text{ matched}\}
 +\frac{2}{\sigma}\left(Z_g+\sum_u\frac{s_u}{m}W_{ug}\right)\right],
 \qquad
 \Phi=2^{-\kappa}\sum_g\Phi_g . \label{potential}
\end{align}
Products and sums over $u$ here concern activated nodes only. The coefficient of a free good is determined by its value at risk. In particular, a free good with no present or future charge costs zero, irrespective of its load.

\begin{lemma}[One-step bound]\label{onestep}
Under the distribution of \Cref{attempt}, the expected new $\Phi$ is at most its current value. Cancelling unused attempts cannot increase $\Phi$.
\end{lemma}
\begin{proof}
Fix a good $g$ and suppress its index. Consider one attempt at $u$. For an upper bound, charge all $m$ future attempts of the child $v=v(P)$ whenever it exists, even if its agent is already active. Relative to the multiplicative part of \Cref{potential} with the current attempt removed, the additional factor is at most
\[
 Q_P=2^{I_P}(1+U_v/m)^m\le(1+I_P)(1+2U_v)\le 1+I_P+4U_v\le6.
\]
We used $e^a\le1+2a$ on $[0,1]$. The additional charge inside the parentheses is at most $D_P=d_PJ_P+W_v$. For a blank take $Q_P=1$ and $D_P=0$. By \Cref{attempt},
\begin{align*}
 \E Q_P&\le1+\frac1{16m}\sum_P\lambda_P(I_P+4U_v)
          \le 1+U_u/m,\\
 \E[Q_PD_P]&\le\frac6{16m}\sum_P\lambda_P(c_PJ_P+W_v)
          \le W_u/m.
\end{align*}
The first bound pays for multiplying all other charges. The second pays for the new charge including its own multiplier. More explicitly, if $H$ is the square bracket after removing the current attempt, the new expected bracket times its additional multiplier is at most
\[
 (1+U_u/m)H+\frac{2W_u}{\sigma m}
 \le (1+U_u/m)\left(H+\frac{2W_u}{\sigma m}\right).
\]
This is the desired bound for $g$. Cancelling attempts only removes nonnegative charges and factors at least one.
\end{proof}

\subsubsection{Choosing the disjoint initial paths}\label{initial}
We choose exactly $\nu$ initial paths, keeping the starting potential small. First imagine independently activating the depth-one nodes with probabilities $x_u$. For fixed $g$, put $A_{ug}=(1+U_{ug}/m)^m\le1+2U_{ug}\le3$. Then the expected product of the activated factors is
\[
 \prod_{u\in\mathcal D}\big(1+x_u(A_{ug}-1)\big)\le e^2
\]
by \Cref{rootbounds}. The expected product times the sum of the activated $W_{ug}$ is at most $3e^2\sum_u x_u W_{ug}$, by conditioning on each corresponding node being activated. There are at most $n$ matched goods. Thus the expected starting potential is at most
\[
 2^{-\kappa}e^2 n(1+6/\sigma)<1/8.
\]

As a function of the terminal arc flows $x_u$, this expectation is a multilinear polynomial with nonnegative coefficients. Indeed, expand \Cref{potential} in the activation indicators, replace repeated powers of an indicator by that indicator, and use independence. We can evaluate it without expansion. For the term with charge $W_{ug}$ use
\[
 x_u A_{ug}W_{ug}\prod_{w\in\mathcal D\setminus\{u\}}\big(1+x_w(A_{wg}-1)\big).
\]
The expectation is concave when two terminal arc flows vary in opposite directions by equal amounts.

In the split network for the initial paths use a common source and sink, integral capacities and one terminal arc to the sink for each possible endpoint. If a fractional arc remains, the undirected multigraph of fractional arcs contains a cycle, since net demands are integral. Vary the flow around a simple such cycle in both directions to the first integer on any of its arcs. This changes either no terminal arc or exactly two in opposite directions. One extreme does not increase the expectation. Repeat until integral, then discard circulations. No originally zero terminal arc becomes positive. We obtain $\nu$ disjoint initial paths whose endpoints, now activated deterministically, have $\Phi<1/8$. We keep all precomputed local normalized flows unchanged. From now on we only need their nodewise bounds and recurrences.

\subsubsection{Finishing each activated node}
While processing one node, introduce a temporary potential to ensure that it reaches value $\sigma$. Put $r=1-\Gamma/(128m)\in(0,1)$. After $j$ attempts with actual gains $d_1,\ldots,d_j$ (zero on blanks), while the node is unfinished, use
\[
 Y=2^{\lceil\Gamma\sigma\rceil}r^{m-j}\prod_{a=1}^j(1-\Gamma d_a/2).
\]
Set $Y=0$ when the node reaches $\sigma$. Its initial value is at most
\[
 2\exp\big((\ln 2)\Gamma\sigma-\Gamma/128\big)
 \le 2e^{-\Gamma/256}<1/(8n).
\]
In each attempt either we find a violated cut, or \Cref{attempt} gives $\E[1-\Gamma d_{j+1}/2]\le r$. By \Cref{onestep} we can choose a positive-probability outcome that does not increase $\Phi+Y$. Evaluate the sum explicitly for all possibilities and choose a minimizer. When the node succeeds, cancel its remaining attempts.

At most $n$ nodes ever start processing because each agent is activated only once. Hence $\Phi+Y$ stays below $1/4$ including all the additions of fresh temporary potentials. If a node were still unfinished after $m$ attempts, then $0\le\Gamma d_a\le1$ and $1-z/2\ge2^{-z}$ on $[0,1]$ would imply
\[
 Y\ge 2^{\lceil\Gamma\sigma\rceil-\Gamma\sum_a d_a}
 =2^{\lceil\Gamma\sigma\rceil-\Gamma f(S)}\ge1,
\]
a contradiction. Thus either we exhibit a violated cut or every activated node finishes.

\paragraph{Deleting paths.}
At termination every matched good has load at most $\kappa$, since otherwise it alone would give $\Phi\ge1$. Delete every path ending at a free good of load greater than $\kappa$. Free goods can occur only at path ends. By \Cref{potential},
\[
 \sum_{\substack{g\text{ free}\\N_g>\kappa}} Z_g\le (\sigma/2)\Phi<\sigma/2 .
\]
The deleted paths therefore cost less than $\sigma/2$ in total supporting weight over all agents. Every activated agent retains a set of first goods of value at least $\sigma/2$. No path ending at an owner is deleted. All such endpoints have been activated, and only initial endpoints can be uncovered agents. The activated labels give exactly the set $\mathcal X$ required in \Cref{exchange}.

\subsection{Oracle implementation and running time}\label{time}
\begin{proof}[Completion of the proof of \Cref{exchange}]
We use the ellipsoid method for rational polyhedra \citep{gls}. Check the explicit flow and budget constraints first. If these hold, run \Cref{round} on the candidate. Whenever the procedure returns a cut, it is a violated inequality of the fixed relaxation. Whenever it returns paths, stop the feasibility algorithm and output the exchange. We never declare a candidate feasible merely because the inspected cuts passed.

For clarity, imagine completing this to a full strong separation oracle by exhaustive testing when the rounding outputs paths. The feasibility algorithm with this completed oracle has a polynomial bound on the number and encoding length of its queries. Our procedure follows the identical execution up to the first time this exhaustive step would be invoked, and stops there. If the solver returns a feasible point without querying it, apply the procedure to that point as well. If the solver instead proves infeasibility, \Cref{feasible} allows rejection. This argument also covers a lower-dimensional feasible region.

There are at most $1+n+\cdots+n^h$ nodes, each with a polynomial-size flow network. The coefficients of the explicit constraints and of \Cref{cut} have polynomial encoding length in $n,m$ independent of the value oracle precision. All variables can be bounded explicitly by $n$ using the root constraints. Each node flow has a polynomial-size path decomposition, obtained by successive subtraction. A candidate requires at most $nm$ attempts in total, each using value queries for the current set and its one-good extensions. A repeated arrival at an activated label incurs no further recursive calls.

All potential comparisons can be done with rationals of polynomial bit length in the explicit program size, the query point length and $B$. In particular, the subtree recurrences use normalized amounts $x_v/x_u$ when summed over a child, so these factors telescope along a branch. Equivalently, compute unnormalized subtree totals by addition before dividing once. The powers in \Cref{potential} have exponents at most $m$ per activated node, and at most $nm$ paths are recorded. The temporary potential has at most $m$ rational factors and $\Gamma<m$. The endpoint rounding preserves a common denominator of the initial flow. Evaluating the displayed products directly therefore suffices. The number of value queries and arithmetic operations is $n^{O(h)}\poly(m)$, with bit time $n^{O(h)}\poly(m,B)$.
\end{proof}

{\renewcommand{\poly}{\penalty300\mathrm{poly}}\thmmain*}
\begin{proof}
Let $\lambda$ be the largest minimum singleton value in a matching covering all agents, or zero if there is no such matching. Compute it by threshold matching. Subadditivity shows that
\[
 \lambda\le\OPT\le m\lambda .
\]
Indeed, in an optimal allocation each bundle has a good worth at least $\OPT/m$ when $\OPT>0$. If $\lambda=0$, any allocation is optimal. A single agent can receive all goods. Otherwise try $T=2^j\lambda$ for $0\le j\le\lceil\log m\rceil$ and retain the best verified allocation. One target belongs to $(\OPT/2,\OPT]$. For that target, \Cref{alg} and \Cref{exchange} give everyone normalized value at least $\delta$. The approximation factor is at most $2\Gamma$.

Including the matching computations and the $O(\log m)$ trials, the number of queries is $n^{O(b)}\poly(m)$ and the bit running time is $n^{O(b)}\poly(m,B)$. Since $n^{1/h}\le\max\{2,n^{1/b}\}$ and $\kappa t_{\max}^2=O(\log^3 n)$, the factor is $O(n^{1/b}+\log^3 n)$ with an absolute implied constant. For explicit additive valuations we can implement each query in polynomial time in $L$, with $B$ polynomial in $L$.

For $0<\eps\le1$ take $b=\lceil1/\eps\rceil$. Then $n^{1/b}\le n^\eps$ and $(\ln n)^3\le(3/(e\eps))^3n^\eps$, by maximizing $y^3e^{-\eps y}$ over $y\ge0$. This gives the first consequence with an explicit dependence on $\eps$. For the second, take $b=\lceil\ell/\log\ell\rceil$. Then $n^{1/b}\le\ell$ and $b=O(\log n/\log\log n)$. All roots and logarithmic ceilings used here can be evaluated by integer comparisons.
\end{proof}

\section{Hardness of Approximation}\label{gap}
We prove \Cref{hardness,quant,accuracy} using a common gap construction. \Cref{masterthm} turns two kinds of consistency problems into gap instances of Santa Claus, and \Cref{sound} bounds how many terminal goods an allocation of high minimum utility can reach. \Cref{decision} explains how an approximation algorithm decides a gap instance. \Cref{sources} groups the choices of each source problem, which trades the size of the instance against the gap, and \Cref{cliqueproof,satproof,timeproof} choose the number of groups to prove the three theorems.

\subsection{Two ways to specify compatible choices}
Let $K,H\ge1$ be integers. We use two problems in which we must select one choice from each of $K$ lists. The budget $H$ bounds the number of bits needed to name a choice in one list.

\begin{definition}[Lists with equality constraints]\label{wires}
Each list has at most $H$ ports and at most $2^H$ choices, each assigning a bit to every port of that list. A wire joins two ports on different lists and requires their bits to agree. Each port belongs to one wire. The question is whether one can choose one entry per list satisfying every wire.
\end{definition}

A choice may copy the same bit to many ports, using one port per copy.

\begin{definition}[$K$-list XOR]\label{xor}
Each list contains at most $2^H$ vectors in $\mathbb F_2^{d_\oplus}$, where $d_\oplus\le KH$. The question is whether one can choose one vector per list so that their bitwise XOR is zero.
\end{definition}

A prescribed XOR target can be absorbed into the first list. An empty list in either problem gives an immediate negative answer. The next lemma turns the consistency condition into an approximation gap.

\begin{lemma}[Gap construction]\label{masterthm}
There are absolute constants $c_\star,C_\star>0$ with the following property. Given nonempty lists as in \Cref{wires} or \Cref{xor}, set $d=3$ or $d=4$, respectively. For $H\ge K^d$, one can deterministically construct in time $2^{C_\star H}$ an additive Santa Claus instance and an integer $A$ with
\[
 2^{c_\star H}\le n\le 2^{C_\star H},\qquad n\le m\le 2n,\qquad
 2^{c_\star H/K^d}\le A\le n.
\]
A yes instance has $\OPT=1$ and a no instance has $\OPT<1/A$. Values lie in $\{0,1/D,1\}$ for a common power of two $D\le n$.
\end{lemma}

\paragraph{Proof outline.}
We encode each choice by a matrix. A query asks for bilinear evaluations of the chosen matrices. The allocation remembers only the action of each matrix on a seed. On the records generated by a fixed matrix, a truthful answer permutes the seeds. A false answer maps many of them to the same output. We use these outputs to name goods. An allocation with high minimum utility would then have to use more distinct goods than are available.

The following proof has three steps. We first encode both source problems and analyze a single query. We then describe the goods and agents. Finally, we count the terminals reachable after the first false answer. Earlier answers on such a path are determined by the choices, and later answers may be arbitrary.

\subsection{A query whose answers are codewords}
The test uses two linear codes. Multiplying three words of the first code coordinatewise must give a word of the second, which has large distance. Write $\mathcal C^{\odot 3}$ for the linear span of all such products.

\begin{lemma}[Multiplicative codes]\label{codes}
Fix $q=2^{14}$. Given an integer $r_0\ge1$, one can deterministically construct, in time polynomial in $r$, generator matrices of linear codes $\mathcal C,\mathcal W\subseteq\GF_q^r$ satisfying
\[
 r_0\le r=O(r_0),\qquad \dim\mathcal C\ge r/16,\qquad
 \mathcal C^{\odot 3}\subseteq\mathcal W,\qquad d_{\min}(\mathcal W)\ge 3r/4.
\]
\end{lemma}
\begin{proof}
We use the construction in Theorem~3.2 and Appendix~A of \citet{www}, which is based on the tower of function fields of \citet{gs} and the basis algorithm of \citet{shum}, with the following choice of pole bounds. The available lengths are $(q-\sqrt q)(\sqrt q)^j$ for integers $j\ge0$. Take the first such length $r\ge r_0$. The ratio between successive lengths is $128$, and the genus is at most $r/127$.

Use the same $r$ evaluation points and the same pole for both codes, so that $\mathcal C$ and $\mathcal W$ are one-point Goppa evaluation codes \citep{goppa,goppa83}. Allow pole orders at most $\lfloor r/12\rfloor$ for $\mathcal C$ and $\lfloor r/4\rfloor$ for $\mathcal W$. The evaluation maps are injective since the pole bounds are less than $r$. Riemann--Roch gives $\dim\mathcal C\ge\lfloor r/12\rfloor+1-r/127\ge r/16$. Pole orders add under multiplication, and $3\lfloor r/12\rfloor\le\lfloor r/4\rfloor$. A nonzero function defining a word of $\mathcal W$ has at most $\lfloor r/4\rfloor$ zeros among the evaluation points. The algorithm in their Appendix~A.2 computes both generator matrices in deterministic polynomial time.
\end{proof}

Cubing a word preserves its support, so $\mathcal C$ also has distance at least $3r/4$.

\paragraph{Representation.}
We now encode the choices for \Cref{masterthm}. After adding auxiliary lists where needed, there will be $J$ lists. Each choice specifies a matrix with entries in $\mathcal C$, supported on at most $s-1$ specified rows and $s-1$ specified columns of a common $P$ by $P$ array. The allowed rows and columns are fixed for each list. We will have $P\le Js$. For Santa Claus we also arrange $r\ge1024J$. A selection of choices is consistent exactly when the chosen matrices sum to zero in the common array. At coordinate $t\in[r]$, write $X_i(t)$ for the chosen matrix restricted to its local rows and columns, padded to size $s$ by $s$ with zeros, including a zero first row and column.

\paragraph{Queries.}
Choose independently a uniform word of $\mathcal C$ for each global row and each global column. At coordinate $t$, restrict these values to list $i$'s rows and columns, pad with zeros and put a one in the first coordinate of the column vector $v_{it}$. Denote the row-side vector by $u_{it}$. The truthful answer is the word
\[
 \chi_i(t)=u_{it}^{\top} X_i(t)v_{it}.
\]
The dummy column contributes zero. Each other term is a product of three codewords, so $\chi_i\in \mathcal W$. A zero sum of matrices always gives $\sum_i \chi_i=0$.

\begin{lemma}\label{test}
For any fixed choices whose global sum is nonzero, $\Pr[\sum_i \chi_i=0]\le q^{-r/32}$.
\end{lemma}
\begin{proof}
A nonzero entry of the sum is supported on a set $S$ of at least $3r/4$ coordinates. Restriction of $\mathcal C$ to $S$ is injective by its distance. Thus $S$ contains an information set of size $\dim \mathcal C$ on which a uniform codeword is uniform and independent across positions. At each such position the global matrix is nonzero. Multiplication by a uniform column vector gives zero with probability at most $1/q$. Otherwise the independent row vector annihilates the product with probability $1/q$. The probability that every test vanishes is at most $(2/q)^{r/16}\le q^{-r/32}$.
\end{proof}

\subsection{Fitting the choices into small local matrices}\label{pack}
In both cases we choose the lower bound $r_0$ in \Cref{codes} as specified below. We identify bits with $0,1\in\GF_q$ and use a common injective linear encoding into $\mathcal C$ of up to $\lfloor r/16\rfloor$ field symbols per cell. Encode shorter strings by padding with zeros. The field has characteristic two. Thus bitwise XOR is field addition on these strings. The linear encoding preserves and reflects a zero sum.

\paragraph{$K$-list XOR.}
Take $J=K$, $P=K^2$, $s=P+1$ and $r_0=\lceil 1024H/K^3\rceil$. Since $H\ge K^4$, we have $r\ge1024J$. Use the entire array for each list. The $P^2$ cells have capacity at least $KH$ bits. Put each vector into the same positions in this array. We have
\[
 Js r=\Theta(H),\qquad r/J=\Theta(H/K^4).
\]

\paragraph{Equality constraints.}
Let $\omega=\lceil\sqrt K\rceil$ and $K'=\omega^2$. Pad to $K'$ lists with single dummy choices. Add $K'$ auxiliary lists. Assign each wire to one auxiliary list so that for every original list $i$ and auxiliary list $j$, at most $\lceil4H/K'\rceil$ wires incident with $i$ are assigned to $j$. To see this, process wires in order. At either endpoint of a new wire, at most $K'/4$ auxiliary lists have reached capacity. A list available at both ends therefore exists.

Replace each wire by two equalities to its auxiliary list. A choice at an auxiliary list specifies one bit for each assigned wire and writes that bit on both incidences. The number of incidences per auxiliary list is at most $K'\lceil4H/K'\rceil=O(H)$, so we can enumerate all its choices in $2^{O(H)}$ time. A consistent choice exists exactly when the original wires can be satisfied.

Take $J=2K'$, $P=\omega^3$, $s=K'+1$ and $r_0=\max\{1024J,\lceil 2^{16}H/(K')^2\rceil\}$. Since $K'\le4K$ and $H\ge K^3$, we have $r_0=\Theta(H/K^2)$. Index original lists by $(\rho_1,\rho_2)\in[\omega]^2$ and auxiliary lists by $(\sigma_1,\sigma_2)\in[\omega]^2$. Reserve for this pair the $\omega$ by $\omega$ block
\[
 \text{rows }(\rho_1,\sigma_1,x),\qquad \text{columns }(\rho_2,\sigma_2,y),\qquad x,y\in[\omega].
\]
Different pairs use disjoint cells. Each list touches only $\omega^2$ rows and $\omega^2$ columns. Each block has $K'\lfloor r/16\rfloor\ge\lceil4H/K'\rceil$ slots. Give each equality its own slot, with its two endpoints contributing to the same slot. The global sum vanishes precisely when the copied bits agree. Now
\[
 Js r=\Theta(H),\qquad r/J=\Theta(H/K^3).
\]
Both layouts have $P\le Js$. In particular, the local matrices can be much smaller than the global array on which the query tests a zero sum.

\subsection{Turning claims into goods}\label{goods}
We next turn agreement with a query into a statement about the number of possible outputs of a map. Use $T_0=4(q-1)$ repetitions, indexed by $(\beta,\iota)\in\GF_q^\times\times[4]$. Put
\[
 D=q^{srT_0},\qquad A=q^{\lfloor r/(128J)\rfloor},\qquad \xi=1/A.
\]
For a fixed local choice $X$, a seed $z$ consists of one vector in $\GF_q^s$ for each of the $rT_0$ positions. There are $D$ seeds. A record stores $z$ and $y=Xz$, with multiplication separately at each position using $X(t)$. For a query and claim $c\in\mathcal W$, define a projection $\pi_{i,c}$ of the record, suppressing the query from the notation. At $(t,\beta,\iota)$ write $\lambda=z_1$ and $w=z-\lambda v_{it}$. Output the $s$ symbols
\[
 (w_2,\ldots,w_s,\ \lambda+\beta(u_{it}^{\top}y-c_t\lambda)).
\]
The concatenated projection has $D$ possible names. Computing it requires no access to the chosen matrix.

\begin{lemma}\label{projection}
On the $D$ seeds of a fixed choice the truthful projection is bijective. Every other allowed claim has at most $Dq^{-3r}$ outputs.
\end{lemma}
\begin{proof}
We have $w_1=0$. For fixed $w$ the last symbol equals
\[
 \beta u_{it}^{\top}X(t)w+\big(1+\beta(\chi_i(t)-c_t)\big)\lambda.
\]
The first $s-1$ outputs determine $w$, and $z=w+\lambda v_{it}$. For a truthful symbol this determines $\lambda$. For a false symbol there is exactly one nonzero $\beta$ for which the coefficient vanishes, losing one field symbol in each of four repetitions. Since $\chi_i,c\in \mathcal W$, any distinct words differ in at least $3r/4$ positions. Seed coordinates vary independently.
\end{proof}

\paragraph{The allocation network.}
There are two kinds of agents, ordinary agents and gates. Every agent except the root has a distinct own good worth one. An ordinary agent also values $D$ outgoing goods at $1/D$ each. A gate has alternatives worth one each and no small goods. Other values are zero. Outgoing goods and alternatives are identified below with other agents' own goods or with ownerless terminal goods.

After $j$ choices a state consists of $j$ triples $(a_i,z_i,y_i)\in[D]^3$, where we identify copy indices, seeds and images $y_i$ with elements of $[D]$ in a fixed way. Include every formal state, with one ordinary agent per state. The empty state is the root. At state $\zeta$ before choice $i$, the outgoing goods belong to $D$ gates indexed by $(\zeta,a_i)$. Each gate can take the own good of any ordinary agent $(\zeta,a_i,X)$ for $X$ in list $i$. This agent's outgoing goods belong to the states
\[
 \zeta\mathbin{\|}(a_i,z,Xz),\qquad z\in[D].
\]
Coincident states use the very same own good. Only the record and copy index persist. This omission of the matrix name is what keeps the size small.

\subsection{Counting terminals and proving the gap}\label{sound}
The number of queries is $q^{2P\dim \mathcal C}$, a divisor of $D^J$ since $P\le Js$. Repeat each query equally often, giving $D^J$ distinct tags. From each final state branch over the $J$ base-$D$ digits of a tag. For each final state and each proper nonempty digit prefix make a fresh ordinary agent, and for each final state and full tag a gate. The $D$ outgoing goods at each step are the own goods of the children. The query gate can take a terminal good named
\[
 (\text{tag},a_1,\ldots,a_J,d_1,\ldots,d_J),\quad d_i\in[D],
\]
exactly when there exist claims $c_i\in \mathcal W$ with $\sum_i c_i=0$ and $d_i=\pi_{i,c_i}(z_i,y_i)$ for every $i$. Include all $D^{3J}$ terminal goods. Their names omit the claims.

It will be useful to view this construction as a directed acyclic graph $G$. Its vertices are the agents and the terminals. Each outgoing good of an ordinary agent, or alternative of a gate, gives an arc to its owner or to the corresponding terminal. Call $(\zeta,a_i,X)$ a \emph{choice vertex} at stage $i$. The states after all $J$ choices are the \emph{final states}. A rooted out-tree in $G$ has a unique directed path from the root to every vertex in the tree. \Cref{fig:network} shows one choice stage and the final stage.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>={Stealth[length=2mm]},
 ord/.style={circle,draw=scagent,thick,fill=scagent!8,minimum size=5.2mm,inner sep=0pt},
 gate/.style={diamond,draw=scgate,thick,fill=scgate!10,minimum size=6.6mm,inner sep=0pt},
 term/.style={rectangle,draw=scgood,thick,fill=scgood!12,minimum size=4.6mm,inner sep=0pt},
 arc/.style={->,thick,black!65},
 lab/.style={font=\footnotesize,text=black!80},
 elab/.style={font=\scriptsize,text=black!70,fill=white,inner sep=1pt}]
\node[ord,fill=red!12,draw=red!60!black,label={[lab]below:$\zeta$}] (z) at (0,0) {};
\node[gate,label={[lab]below:$(\zeta,a_i)$}] (g) at (2.4,0) {};
\node[ord,label={[lab]above:$(\zeta,a_i,X)$}] (c1) at (5.0,0.65) {};
\node[ord,label={[lab]below:$(\zeta,a_i,X')$}] (c2) at (5.0,-0.65) {};
\node[ord,label={[lab]right:$\zeta\mathbin{\|}(a_i,z,Xz)$}] (s1) at (7.9,1.0) {};
\node[ord,label={[lab]right:$\zeta\mathbin{\|}(a_i,z',Xz')=\zeta\mathbin{\|}(a_i,z',X'z')$}] (s2) at (7.9,0) {};
\node[ord,label={[lab]right:$\zeta\mathbin{\|}(a_i,z'',X'z'')$}] (s3) at (7.9,-1.0) {};
\draw[arc] (z)--node[elab,above=2pt]{$a_i\in[D]$} (g);
\draw[arc] (g)--node[elab,above left=-1pt]{$X$} (c1);
\draw[arc] (g)--node[elab,below left=-1pt]{$X'$} (c2);
\draw[arc] (c1)--node[elab,above]{$z$} (s1);
\draw[arc] (c1)--node[elab,pos=.62,above]{$z'$} (s2);
\draw[arc] (c2)--node[elab,pos=.62,below]{$z'$} (s2);
\draw[arc] (c2)--node[elab,below]{$z''$} (s3);
\node[lab,anchor=west] at (-0.3,1.75) {\textbf{choice stage $i$}};
\draw[black!25] (-0.3,-1.72)--(15.6,-1.72);
\node[lab,anchor=west] at (-0.3,-2.15) {\textbf{final stage}};
\node[ord,label={[lab]below:final state}] (f) at (0,-3.0) {};
\node[ord] (p1) at (2.4,-3.0) {};
\node[lab] (dots) at (4.0,-3.0) {$\cdots$};
\node[ord] (pj) at (5.6,-3.0) {};
\node[gate,label={[lab]below:(final state, tag)}] (q) at (8.0,-3.0) {};
\node[term,label={[lab,align=center]below:$(\text{tag},a_1,\ldots,a_J,d_1,\ldots,d_J)$}] (t) at (12.6,-3.0) {};
\draw[arc] (f)--node[elab,above=2pt]{digit $1$} (p1);
\draw[arc] (p1)--(dots); \draw[arc] (dots)--(pj);
\draw[arc] (pj)--node[elab,above=2pt]{digit $J$} (q);
\draw[arc] (q)--node[elab,above=2pt,align=center]{some $c_i\in\mathcal W$ with $\sum_ic_i=0$\\ and $d_i=\pi_{i,c_i}(z_i,y_i)$} (t);
\begin{scope}[xshift=8.6cm,yshift=1.75cm]
\node[ord,minimum size=4.2mm] at (0,0) {}; \node[lab,anchor=west] at (0.25,0) {ordinary agent};
\node[gate,minimum size=5.4mm] at (3.0,0) {}; \node[lab,anchor=west] at (3.3,0) {gate};
\node[term,minimum size=3.8mm] at (4.55,0) {}; \node[lab,anchor=west] at (4.8,0) {terminal good};
\end{scope}
\end{tikzpicture}
\caption{The directed graph $G$. An arc from an agent points to the owner of one of its outgoing goods or alternatives, or to a terminal good. Ordinary agents have $D$ outgoing goods worth $1/D$ each, and gates have alternatives worth one each. Top: a state $\zeta$ before choice $i$, one of its $D$ gates and two of the gate's choice vertices. The states record only the copy index, the seed and its image, so different matrices can lead to the same state. Bottom: from a final state, the $J$ digits of a tag lead through ordinary agents to a query gate, which can take a terminal good whenever suitable claims exist.}\label{fig:network}
\end{figure}

\paragraph{Completeness.}
Use a fixed zero-sum selection. Starting at the root, give each reached ordinary agent all outgoing goods. Each displaced selection gate takes the selected matrix agent's good. Distinct histories of copy indices and seeds lead to distinct states. Give every reached matrix agent and every reached query-prefix agent all their outgoing goods. At every reached query gate use truthful claims. For a fixed tag and copy indices, \Cref{projection} gives a bijection from seed tuples to terminal outputs. Thus each terminal is reached exactly once. Unreached agents keep their own goods. The root's total value is one, so $\OPT=1$. In graph terms, we have an out-tree spanning all terminals with $D^{2i-1}$ choice vertices at stage $i$ and $D^{2J}$ final states.

\paragraph{Soundness.}
For a fixed list of matrices, \Cref{test} bounds the number of queries that accept truthful claims. Different paths may choose different matrices. We will charge a terminal reached with truthful claims to a final state and every other terminal to the choice vertex of its first false claim.

\begin{lemma}[Counting terminals]\label{count}
Suppose no selection sums to zero. In any rooted out-tree in $G$, let $u_i$ count its choice vertices at stage $i$, let $u_{\rm fin}$ count its final states, and let $\mu$ be the fraction of the $D^{3J}$ terminals it reaches. Then
\[
 \mu\le q^{-r/32}\frac{u_{\rm fin}}{D^{2J}}+
       q^{-2r}\sum_{i=1}^J\frac{u_i}{D^{2i-1}}.
\]
\end{lemma}
\begin{proof}
For each reached terminal, fix one tuple of claims witnessing the last arc on its path. Truth is measured against the matrices on that path. Each final state in the tree has a unique history, even though its label omits the matrices. By \Cref{test}, at most $q^{-r/32}D^J$ tags have truthful answers summing to zero for that history. Each such tag determines at most one terminal with all claims truthful. This accounts for at most $u_{\rm fin}q^{-r/32}D^J$ terminals.

Now fix $i$, a choice vertex at stage $i$ and a tag. Consider paths through this vertex whose first false claim is at $i$. The path to the vertex fixes $X_i$ and $a_i$ before the seed $z_i$ is chosen. It also fixes all earlier copy indices, records and choices. Since the earlier claims are truthful, the earlier outputs are fixed as well. There are at most $q^r$ possibilities for the false word $c_i$. For each such word, \Cref{projection} bounds the number of current outputs over \emph{all} seeds by $Dq^{-3r}$. There are at most $D^{2(J-i)}$ possible suffixes of copy indices and outputs, regardless of how the later choices depend on the earlier seeds. Thus these paths account for at most
\[
 D^J \sum_{i=1}^J u_i\,q^r Dq^{-3r}D^{2(J-i)}
\]
terminals when summed over the tags and choice vertices. Adding the two counts and dividing by $D^{3J}$ proves the claim.
\end{proof}

Suppose an allocation has minimum utility at least $\xi=1/A$. Trace displacements from the root. At each reached ordinary agent retain exactly $\xi D$ assigned outgoing goods, an integer. At each reached gate retain one assigned alternative. This is possible because every reached nonroot agent has lost its own good. The retained arcs form an out-tree. Indeed, the layers preclude cycles and two incoming arcs at the same vertex would use the same good twice.

There are two branching steps per choice and $J$ further steps for the tag. Thus $u_i=(\xi D)^{2i-1}$, $u_{\rm fin}=(\xi D)^{2J}$ and $\mu=\xi^{3J}$. If no selection sums to zero, \Cref{count} gives
\[
 \xi^{3J}\le q^{-r/32}+Jq^{-2r}
       <q^{-3r/128}\le\xi^{3J},
\]
a contradiction. The strict inequality uses $r\ge1024J$, and the last inequality follows from $A=q^{\lfloor r/(128J)\rfloor}$. The counting lemma itself did not require the lower bound $1024J$ on $r$.

\paragraph{Size.}
There are $D^{4J}$ query gates. Counting all prefixes and matrix agents gives $D^{4J}\le n\le 2^{O(H)}D^{4J}$, and $m=n-1+D^{3J}$. Thus $D\le n$ and $n\le m\le 2n$. Enumerating $q^{rJ}$ possible claim tuples per gate suffices. Since $Jsr=\Theta(H)$ and $\log A=\Theta(r/J)$, even the dense input can be written in $2^{O(H)}$ time. This proves \Cref{masterthm}.

\subsection{Using an approximation to decide a gap instance}\label{decision}
Suppose we have an $\alpha$-approximation and $\alpha(n)\le A/2$ on the instance of \Cref{masterthm}. Accept if the algorithm returns a valid allocation with minimum utility at least $1/A$. This is correct for a deterministic approximation. For a randomized algorithm, suppose instead that the guarantee is on the expectation of the minimum utility, and the running time is polynomial in expectation. Let $Z$ be the minimum utility returned on a yes instance. Since the root's total value is one, $0\le Z\le1$. Thus
\[
 2/A\le \E Z\le 1/A+\Pr[Z\ge1/A].
\]
If $P_0$ bounds the expected running time, truncate each trial after $2AP_0$ steps. This loses probability at most $1/(2A)$ by Markov's inequality, including when time and utility are correlated. In $4A$ independent trials the failure probability is at most $e^{-2}$. No valid allocation on a no instance passes the test. A constant probability of achieving the factor instead permits constant truncation and repetition factors. In each case the overhead is polynomial in the constructed size since $A\le n$.

\subsection{Grouping choices}\label{sources}
We use $t$ groups to reduce the number of bits in a single choice. The price is a smaller gap. Write $V$ for the number of vertices or the maximum list length and $x_k=k\log(2V)$. For $k$-list Sum and $k$-list XOR we seek one entry per list with a prescribed sum or XOR. Assume the entries and target have $O(x_k)$ bits. For Subset Sum assume the $N$ integers and target have $O(N)$ bits. The table gives the amount $x$ of information to group and the exponent $a$ governing the loss in the gap.

\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lcccc@{}}
\toprule
Source & $x$ & Upper bound on $t$ & Number of lists & $a$\\
\midrule
CNF-SAT or Circuit SAT & $N$ & $N$ & $t$ & 3\\
$k$-list XOR & $x_k$ & $k$ & $t$ & 4\\
$k$-Clique or $k$-list Sum & $x_k$ & $k$ & $O(t^2)$ & 6\\
Subset Sum & $N$ & $N$ & $O(t^2)$ & 6\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}[Grouping]\label{grouping}
For any row of the table and any integer $t$ between one and the indicated upper bound, one can either detect a no instance or construct the corresponding gap instance of \Cref{masterthm}. For any integer $H\ge C_0\max\{x/t,t^a\}$, the construction takes time $2^{O(H)}$ and gives $\log n=\Theta(H)$ and $\log A=\Omega(H/t^a)$, for a sufficiently large constant $C_0$. In particular, if $t^{a+1}\le x$, we can achieve
\begin{equation}\label{eq:budget}
 \log n=\Theta(x/t),\qquad \log A=\Omega(x/t^{a+1}),\qquad
 \text{construction time }2^{O(x/t)}.
\end{equation}
\end{lemma}
\begin{proof}
The lists constructed below have at most $2^{O(x/t)}$ choices each. In the equality case they have $O(x/t)$ ports per list. In the XOR case the dimension is $O(x)$. An empty list certifies a no instance. For the respective exponents $d$ in \Cref{masterthm}, the list counts give $K^d=O(t^a)$. Thus any budget $H$ as in the statement suffices and gives $\log A=\Omega(H/K^d)=\Omega(H/t^a)$. Taking $H=\lceil C_0x/t\rceil$ when $t^{a+1}\le x$ yields \Cref{eq:budget}. It remains to construct the lists.

\paragraph{SAT and circuits.}
Take $N$ to be the number of literal occurrences plus clauses and variables, or the number of gates, inputs and wires for a bounded fan-in circuit. A long clause can be implemented by a tree of binary OR gates. Express the circuit by constant-size truth-table constraints, one per gate, and force its output to one. Partition these constraints evenly into $t$ groups. A choice is a satisfying assignment to the variables occurring in the group. Each group uses $O(N/t)$ bits. For each variable, link consecutive groups containing it by a wire, using at most two ports per group for that variable. Local satisfaction and these equalities are equivalent to global satisfaction.

\paragraph{XOR.}
Partition the $k$ lists evenly into $t$ groups. In each group enumerate the possible XORs of one entry per constituent list, using at most $V^{\lceil k/t\rceil}$ choices. The dimension is at most $tH$ for large enough $C_0$. Use the XOR part of \Cref{masterthm}. No promise on the number of zero-sum tuples is needed.

\paragraph{Clique.}
Divide the $k$ positions into $t$ blocks of size at most $\lceil k/t\rceil$. Make a list for every block, and one for every unordered pair of blocks. Its choices are all assignments of vertices to its positions forming a clique, with distinct vertices. For each block, order the lists containing it and equate the vertex names of that block in consecutive lists. A list has at most two blocks and each has at most two neighbors in its chain. Thus $O(x_k/t)$ ports suffice, even though the graph can be dense. Each list can be generated in $V^{O(\lceil k/t\rceil)}$ time. Agreement defines a global clique because every pair of positions is checked together. The construction also works with vertex domains specific to each position, including $k\times k$ Clique with one vertex required in each row.

\paragraph{Integer sums.}
For $k$-list Sum, group the lists as for XOR and tabulate each group's partial sums. For Subset Sum, split the $N$ numbers into $t$ groups and tabulate all subset sums in each. In both cases there are $t$ tables of at most $2^{O(x/t)}$ entries each, of bit length $O(x)$. Subtract the minimum in each table from its entries and from the target. Reject impossible targets. Pad to a common length covering even the sum of all table maxima.

Split the length into $t$ chunks of $O(x/t)$ bits. Use one list for each pair (table, chunk). A local choice specifies the index of an entry of the table, the incoming partial sum chunk from the preceding table, and a carry bit from the next less significant chunk of the same addition. Compute the outgoing chunk and carry by ordinary addition, reading the chunk of the indexed entry locally. Equate adjacent copies of the table index along its row. Connect outgoing chunks to the next row and carries to the next chunk by equality wires. Force the initial sum, initial carries and overflow bits to zero and the final sum to the target. These are local restrictions. Each choice uses $O(x/t)$ bits and has $O(x/t)$ ports. The $t^2$ lists describe exactly the desired sums.
\end{proof}

\subsection{Parameterized hardness}\label{cliqueproof}
We use the standard convention that an FPT algorithm on inputs of bit length $L$ and parameter $k$ runs in time $f(k)\poly(L)$ for a computable $f$. An FPT reduction must also bound the output parameter by a computable function of the input parameter.

Assume $2\le k\le V$. For Clique with $t=k$ groups, \Cref{grouping} allows any integer budget
\[
 H\ge C_0\max\{\log(2V),k^6\}.
\]
For absolute constants $c_0,c_1,c_2>0$, the construction takes time $2^{O(H)}$ and satisfies
\begin{equation}\label{eq:cliquebudget}
 c_0H\le\log n\le c_1H,\qquad \log A\ge c_2H/k^6.
\end{equation}
We may fix rational constants throughout by weakening the bounds. An empty list gives an immediate negative answer.

\thmhardness*
\begin{proof}
Let $\tau$ be a computable cutoff for the approximation factor $\alpha$ as in \Cref{effective}. Given $k$, set $b=\lceil2c_1 k^6/c_2\rceil$. Choose the smallest permitted integer $H$ with $c_0H\ge\log\tau(b)$ and $c_2H/k^6\ge2$. We have $n\ge\tau(b)$, so
\[
 \log\alpha(n)\le\frac{\log n}{b}\le\frac{c_2H}{2k^6}\le\frac{\log A}{2}.
\]
Thus $\alpha(n)\le\sqrt A\le A/2$. The test in \Cref{decision} decides Clique. Including the computation of $\tau(b)$, the time is $f(k)V^{O(1)}$ for a computable function $f$. Since $k$-Clique is $\mathrm{W[1]}$-complete \citep{df}, this proves the theorem.
\end{proof}

The same reduction gives a parameterized promise problem. Only the two cases in the statement are promised. On all other inputs, including those in the gap, either answer is allowed.

\begin{corollary}[Parameterized gap problem]\label{promise}
Distinguishing $\OPT=1$ from $\OPT<n^{-1/b}$, parameterized by the positive integer $b$, is in $\mathrm{XP}$ and is $\mathrm{W[1]}$-hard.
\end{corollary}
\begin{proof}
In \Cref{eq:cliquebudget} take the smallest allowed budget and $b=\lceil c_1 k^6/c_2\rceil$. Then $A\ge n^{1/b}$ and the reduction takes time $2^{O(k^6)}V^{O(1)}$. For an empty list use a fixed instance of optimum zero.

For membership we can allow every instance with $\OPT\ge1$ on the yes side. Use \Cref{main} with accuracy parameter $2b$. Its factor is at most $C_{\rm alg}(2b)^3 n^{1/(2b)}$ for a fixed positive integer $C_{\rm alg}$. For $n\ge(C_{\rm alg}(2b)^3)^{2b}$ this is at most $n^{1/b}$, so we test the returned allocation against $n^{-1/b}$ by raising its value to the $b$th power. Below this threshold we may assume $m\ge n\ge2$, since the other cases are immediate. Cap each value at one and round down to a multiple of $1/(2bm)$. Process goods one at a time, recording all attainable vectors of rounded utilities, truncating each coordinate at one. The number of states is at most $(2bm+1)^n$, polynomial in $L$ for fixed $b$ in this range. Accept if all coordinates can reach $1-1/(2b)$. A yes instance loses at most $1/(2b)$ per agent. A no instance cannot pass, since Bernoulli's inequality gives $1-1/(2b)\ge2^{-1/b}\ge n^{-1/b}$.
\end{proof}

\paragraph{Without a computable cutoff.}
For an arbitrary factor $\alpha(n)=n^{o(1)}$, interleave all admissible Clique groupings in \Cref{grouping} with exhaustive search. Accept on any allocation of value at least $1/A$, or return the exhaustive answer when it finishes. Each fixed $t$ eventually has $\alpha(n)\le A/2$ uniformly in $V$, since $A\ge n^{\Omega(1/t^6)}$ and $\log n=\Omega(k/t)$. Its running time is $V^{O(k/t)}$ with an absolute constant in the exponent. Hence one correct algorithm takes $V^{o(k)}$ time on yes instances. For each fixed $\eta>0$, choosing one sufficiently large $t$ and hardwiring its cutoff gives a separate $V^{\eta k+O(1)}$-time algorithm on all inputs, using exhaustive search below the cutoff.

If the algorithm also returns $U$ with $\OPT\le U\le\alpha(n)z$ for its allocation value $z$, reject as soon as $U<1$. On a no instance any trial with $\alpha(n)\le A/2$ has $U<\alpha(n)/A\le1/2$, giving $V^{o(k)}$ time on all inputs. If $\lceil\log\alpha(n)\rceil$ is computable in time polynomial in $n$, take $U=2^{\lceil\log\alpha(n)\rceil}z$ and apply the argument to the subpolynomial bound $2\alpha(n)$.

\subsection{From the approximation factor to SAT running time}\label{satproof}
By \Cref{grouping}, the SAT construction with $t$ groups has size $2^{O(N/t)}$ and logarithmic gap $\Omega(N/t^4)$. We first show how to select a suitable size even when $\alpha$ has large jumps.

\thmquant*
\begin{proof}
For some absolute $a_0,a_1>0$, when $t^4\le N$ we have $\log n\le a_0N/t$ and $\log A\ge a_1N/t^4$. Fix an integer $\beta_0\ge\max\{1,a_0\}$. Scan integers $y=2,3,\ldots$ until, with $j=\lfloor\log y\rfloor$,
\begin{equation}\label{eq:invert}
 j^4\ge C_{\rm inv} N^3\lceil\log(2\alpha(y))\rceil
\end{equation}
for a sufficiently large absolute integer $C_{\rm inv}$. The test uses only integers, since $\lceil\log(2\alpha(y))\rceil=1+\lceil\log\alpha(y)\rceil$. Since $\alpha$ is polynomially bounded, the scan terminates. It stops by $y=F_\alpha^{-1}(CN)$ for an absolute $C$, since $j\ge(\log y)/2$ and $\lceil\log(2\alpha(y))\rceil\le2\log(2\alpha(y))$. This uses the first crossing of the threshold and requires no monotonicity of $F_\alpha$. The entire scan costs $y^{O(1)}$.

If $j>N$, use exhaustive search. Otherwise take $t=\lceil \beta_0N/j\rceil\le 2\beta_0N/j$. By \Cref{eq:invert}, $t^4\le N$ for $C_{\rm inv}\ge(2\beta_0)^4$. We obtain $n\le 2^j\le y$ and
\[
 \log A\ge \frac{a_1j^4}{(2\beta_0)^4N^3}
      \ge\log(2\alpha(y))\ge\log(2\alpha(n))
\]
by increasing $C_{\rm inv}$ if necessary. The construction and test of \Cref{decision} take $2^{O(N/t)}=y^{O(1)}$ time. This proves the claim.
\end{proof}

The argument also works given a rational upper estimate $\widehat\alpha(y)\in[\alpha(y),2\alpha(y)]$ computable in time polynomial in $y$. Use it in the scan. The rounded logarithm increases by at most one, so only the absolute constant in the inverse bound changes.

\paragraph{Reading the SAT bounds.}
Put $y=2^j$. It suffices to have $j^4\ge C_{\rm inv}N^3\lceil\log(2\alpha(2^j))\rceil$. For the first row, the logarithm on the right is $O(j/(\log j)^{3/2+3\eps})$. Take $j$ a sufficiently large multiple of $N/(\log N)^{1/2+\eps}$. For the second row we require $j^{3+\eps}\ge C' N^3$, so $j=O(N^{3/(3+\eps)})$ suffices. For polylogarithmic and constant factors the logarithm on the right is $O(\log j)$ and $O(1)$, respectively, giving the last two rows. We may use nondecreasing upper bounds for the displayed factors. As usual, fixed exponents in explicit running times allow efficient rounding, for example when they are rational.

\paragraph{The number of variables.}
For 3-SAT, $N$ is proportional to the number of variables plus clauses. The last three rows of \Cref{tab:sat} also give a fixed power saving in the number of variables alone. In each case the running time is at most $2^{O(N^\rho)}$ for some fixed $\rho<1$. By the sparsification lemma \citep{ipz,cip}, in the quantitative form stated by \citet{sh}, for a constant $C_3$ and any fixed $0<\eta<1$, a formula on $v$ variables can be expressed as a disjunction of $2^{O(v^{1-\eta})}$ formulas with $O(v^{1+C_3\eta})$ clauses each, within that time times a polynomial in the input length. Choose $\eta=(1-\rho)/(1+C_3\rho)$. Then $\rho(1+C_3\eta)=1-\eta$. Solving all formulas gives time $2^{O(v^{1-\eta})}$ times a polynomial in the input length. In the one-sided randomized case accept if any subinstance accepts. A single satisfiable subinstance suffices to guarantee success probability at least $2/3$.

\subsection{Dependence on the running time exponent}\label{timeproof}
\thmaccuracy*
\begin{proof}
We reduce from $k$-Clique as in the proof of \Cref{hardness}. Given $k$, set $b=\lceil2c_1k^6/c_2\rceil$, compute $c(b)$, and choose the smallest permitted integer $H$ with $c_2H/k^6\ge2\log(2c(b))$. Run the algorithm with $1/\eps=b$. By \Cref{eq:cliquebudget},
\[
 \log\bigl(c(b)n^{1/b}\bigr)\le\log c(b)+\frac{c_1H}{b}\le\Bigl(\frac{c_2H}{2k^6}-1\Bigr)+\frac{c_2H}{2k^6}\le\log A-1,
\]
so the approximation factor is at most $A/2$ and the test in \Cref{decision} decides Clique. Since $H\le C_0\log(2V)+h(k)$ for a computable $h$, the construction takes time $f_1(k)V^{O(1)}$ for a computable $f_1$, and $L=2^{O(H)}$ (\Cref{sizes}). Including the computation of $c(b)$, the total time is therefore $f(k)V^{O(1)}$ for a computable $f$, because $g$ is computable and the polynomial does not depend on $b$. Since $k$-Clique is $\mathrm{W[1]}$-complete \citep{df}, this proves the theorem.
\end{proof}

We now prove the claim stated after \Cref{accuracy}: with $b=1/\eps$, if a single deterministic algorithm computes a $c(b)n^{1/b}$-approximation in time $g(b)n^{p(b)}\poly(L)$, where $c$ is computable, $g$ and $p$ are arbitrary functions, and $p(b)/b^{1/6}\to0$, then a single deterministic algorithm decides $k$-Clique on graphs $G = (V, E)$ in time $|V|^{o(k)}$.

\begin{proof}
Write $b=1/\eps$ and let $p(b)=o(b^{1/6})$ be the exponent of $n$ in the running time. Run a trial for each $1\le t\le k$ in parallel, including all preprocessing. For the trial with $t$ groups choose
\[
 b=B_0t^6,\qquad
 H=\left\lceil C_1\left(\frac{k\lceil\log(2V)\rceil}{t}
     +t^6\lceil\log(2c(b))\rceil\right)\right\rceil ,
\]
with sufficiently large absolute positive integers $B_0,C_1$. The first step of this trial is to compute $c(b)$. By \Cref{grouping}, $\log n=O(H)$ and $\log A=\Omega(H/t^6)$. Choose $B_0$ so that $(\log n)/b\le(\log A)/2$ and then $C_1$ so that $\log(2c(b))\le(\log A)/2$. Thus $c(b)n^{1/b}\le A/2$ in \emph{every} trial. We may return the first completed answer, including a negative one.

For any fixed $t$, the cost of computing $c(b)$, the second term in the budget, and the factor $g(b)$ depend only on $t$. Including the construction, this trial takes at most
\[
 D_t\,V^{C_2(1+p(B_0t^6))k/t}
\]
steps for a finite $D_t$ and an absolute $C_2$. A round-robin simulation incurs at most polynomial overhead in $k$ and the time of the first completed trial. Since $(1+p(B_0t^6))/t\to0$, for every $\eta>0$ a fixed sufficiently large $t$ gives a bound of $V^{\eta k}$ for all sufficiently large $k$, uniformly in $V\ge k$. The algorithm never needs to compute $D_t$ or $g$. This proves the $V^{o(k)}$ bound.
\end{proof}

A $V^{o(k)}$ bound also gives time $2^{o(k\log k)}$ for $k\times k$ Clique, where one vertex must be chosen in every row. Use $V=k^2$ and enforce the row domains in the construction of \Cref{grouping}.

\paragraph{A consequence for SAT.} The same argument applies to SAT with explicit prefactors. Suppose the approximation and time prefactors are at most $2^{O(1/\eps)}$ and the polynomial exponent is $O(\eps^{-\gamma})$ for some fixed $0\le\gamma<1/3$. Use $t=\Theta(N^{1/7})$ groups and $b=\Theta(t^3)$, with sufficiently large constants in $b$ and in the budget $H=\Theta(N/t+t^6)$. As above, $\log A=\Omega(H/t^3)$ pays for both the prefactor and the power of $n$. The resulting SAT algorithm takes $2^{O(N^{(6+3\gamma)/7})}$ time, a fixed power saving in the exponent.

\subsection{Measuring the approximation factor in goods or input bits}\label{sizes}
For either $u=m$ or $u=L$, the instances of \Cref{masterthm} satisfy
\[
 n\le u\le n^{O(1)},\qquad \log u=\Theta(H).
\]
Indeed, $m\le 2n$ and every entry can be written with $O(\log n)$ bits because $D\le n$. Thus \Cref{hardness,quant,accuracy} also hold with approximation factors measured in $u$. For \Cref{hardness} use the cutoff at $u$ and the upper bound on $\log u$ in the choice of $b$. For \Cref{quant} choose the grouping so that $u\le y$ in the inverse calculation, increasing the absolute constant if needed. For \Cref{accuracy} use the upper bound on $\log u$ in the choice of $b$. For the claim after \Cref{accuracy} choose $B_0$ so that $(\log u)/b\le(\log A)/2$. Even replacing the running-time term $n^{p(b)}$ by $u^{p(b)}$ only multiplies the exponent by an absolute constant.

\subsection{Additional quantitative consequences}\label{more}
We keep the bit bounds and notation of \Cref{sources}. We now give the running times for the remaining rows of the grouping lemma.

Suppose a deterministic polynomial-time approximation has factor $2^{O((\log n)^{1-\eps})}$ for a fixed $0<\eps\le1$. The following times suffice.
\begin{center}
\small
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}ll@{}}
\toprule
Problem & Running time\\
\midrule
$k$-list XOR & $2^{O(k^{4/\eps})}V^{O(1)}$\\
$k$-Clique and $k$-list Sum & $2^{O(k^{6/\eps})}V^{O(1)}$\\
Subset Sum & $2^{O(N^{6/(6+\eps)})}$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, with $a,x$ as in \Cref{grouping}, the test of \Cref{decision} succeeds whenever $t^{a+\eps}\le c_3x^\eps$ for a sufficiently small constant $c_3>0$. This follows by comparing $O((x/t)^{1-\eps})$ with $\Omega(x/t^{a+1})$. Take $t$ to be a sufficiently small multiple of $x^{\eps/(a+\eps)}$, rounding down and respecting the cap in the grouping table. Then $t^{a+1}\le x$. Handle bounded exceptional sizes by enumeration. Before capping, this takes time $2^{O(x^{a/(a+\eps)})}$. Capping at $k$ adds at most $O(\log(2V))$ to the exponent. For $x=x_k$ we obtain the stronger time
\[
 V^{O(1)}2^{O((k\log(2V))^{a/(a+\eps)})}.
\]
The displayed table follows from the weighted arithmetic--geometric mean inequality applied to $k^{a/\eps}$ and $\log(2V)$. For $k\times k$ Clique and a constant approximation this also gives the more precise bound $2^{O((k\log(2k))^{6/7})}$.

\paragraph{Randomized versions.}
By \Cref{decision}, the quantitative tests also work for polynomial expected running time and a guarantee on expected minimum utility or a constant probability of attaining the factor. They reject every no instance and accept a yes instance with probability at least $2/3$. For the effective bound this gives a randomized fixed-parameter algorithm for Clique. The deterministic class equality in \Cref{hardness} concerns deterministic approximations.

For the parallel simulation in \Cref{timeproof}, run the repetitions for each trial to completion and take the first answer. A failed trial could finish sooner than a successful one. Amplify each trial to error at most $1/(3k)$ with $O(\log(2k))$ repetitions. A union bound now suffices, and the expected time is bounded using any fixed trial as in the deterministic proof. The resulting bound is on expected time. When an explicit expected-time bound is available, truncation and constant amplification give the same asymptotic bound in worst-case time.

\subsection{Removing the bit bound by randomized compression}\label{long}
The list and Subset Sum implications have versions for arbitrary bit length $w$. These versions use randomness even if the Santa Claus algorithm is deterministic. The time overhead is polynomial in the original input length. The resulting algorithms have one-sided error. The key is to recover a witness and check it on the original input.

\paragraph{XOR.}
Write $x_k=k\log(2V)$ as before. Apply the same uniform random binary linear map to every vector and the target, with output dimension $\lceil x_k\rceil+4$. A true equality survives. For each of at most $V^k$ tuples, a nonzero discrepancy maps to zero with probability $2^{-\lceil x_k\rceil-4}$. Thus with probability at least $15/16$ every tuple has its correct status at once.

\paragraph{Integer sums.}
Write $x=x_k$ for the list problem and $x=N$ for Subset Sum. There are at most $2^x$ candidate selections. If $w>2^x$, exhaustive search is polynomial in the input length. Otherwise, any nonzero difference between a candidate sum and the target has $O(w+\log(2+x))$ bits. The union of the sets of its distinct prime divisors over all nonzero differences therefore has size at most $2^{2x+O(1)}$.

Draw a uniform integer $Q$ from $1$ through $2^{\lceil 5x\rceil}$. By the prime number theorem, with probability $\Omega(1/x)$ it is a prime outside this union. For such a modulus, congruence to the target is equivalent to equality for \emph{every} selection. Bounded $x$ may be handled directly. Reduce all entries and the target to their nonnegative residues. Test ordinary integer equality to the target residue plus $jQ$ for $0\le j\le k$ in the list case or $0\le j\le N$ for Subset Sum. These targets cover all possible congruent sums and have $O(x)$ bits. We need no primality test.

\paragraph{Verification and probability.}
Use the decision algorithm to recover a tuple in an accepting compressed instance. For lists, bisect a list and test its two halves until one choice remains, then continue with the other lists. For Subset Sum fix inclusion or exclusion of each element in turn, subtracting included weights from the target. Keep the original size budgets, padding with zero items if necessary. At most polynomially many decisions are needed. For randomized decisions, amplify by independent repetition to make the probability of any error in one recovery attempt at most $1/10$, using a union bound conditional on each past history.

Check the recovered witness exactly on the original input. A no instance can never pass. On a yes instance, a compression preserving every tuple followed by correct decisions succeeds. Repeating the entire procedure a constant number of times for XOR or $O(x)$ times for integer sums gives success probability at least $2/3$. This explains why compression alone, which can introduce spurious solutions, suffices for a one-sided algorithm after verification.

\section{Applications to Other Problems}\label{apps}
The allocation instance and its directed graph give two different applications of the reduction. For scheduling we translate the loss of a good into a load on a machine. For Directed Steiner Tree we use \Cref{count} directly, charging for the vertices needed to reach the terminals.

\subsection{Unrelated-machine makespan}
We consider the following classical scheduling problem.

\begin{problembox}{Makespan Minimization on Unrelated Machines}
\textbf{Input:} a set of jobs, a set of machines, and for each job and machine a processing time that is either a positive rational or infinite. A machine is eligible for a job if the processing time is finite, and every job has an eligible machine.\par
\textbf{Output:} an assignment of every job to an eligible machine.\par
\textbf{Goal:} minimize the makespan, the maximum over machines of the total processing time of the jobs assigned to the machine.
\end{problembox}

\citet{lst} gave a factor-two approximation and proved NP-hardness below $3/2$. \citet{sv} improved the factor to $2-1/m_{\rm mach}$ for $m_{\rm mach}$ machines. We now prove \Cref{makespan}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
 mach/.style={rectangle,rounded corners=1.5pt,draw=scagent,thick,fill=scagent!8,minimum width=9mm,minimum height=5mm,inner sep=1pt,font=\scriptsize},
 job/.style={circle,draw=scgood,thick,fill=scgood!12,minimum size=4.2mm,inner sep=0pt,font=\scriptsize},
 e/.style={thin,black!55},
 tl/.style={font=\scriptsize,text=black!75,fill=white,inner sep=.5pt},
 lab/.style={font=\footnotesize,text=black!80}]
\node[mach] (P) at (4.1,3.0) {private};
\node[mach] (O) at (0.6,0) {own};
\node[mach] (G1) at (2.6,0) {out $1$};
\node[mach] (G2) at (4.1,0) {out $2$};
\node[lab] at (5.35,0) {$\cdots$};
\node[mach] (GD) at (6.6,0) {out $D$};
\node[job] (U) at (0.6,1.5) {};
\node[job] (j1) at (2.6,1.5) {};
\node[job] (j2) at (4.1,1.5) {};
\node[lab] at (5.35,1.5) {$\cdots$};
\node[job] (jD) at (6.6,1.5) {};
\draw[e] (U)--node[tl,pos=.5]{$1$}(P); \draw[e] (U)--node[tl]{$1$}(O);
\draw[e] (j1)--node[tl]{$1$}(G1); \draw[e] (j2)--node[tl]{$1$}(G2); \draw[e] (jD)--node[tl]{$1$}(GD);
\draw[e] (j1)--node[tl,pos=.4]{$1/D$}(P); \draw[e] (j2)--node[tl,pos=.4]{$1/D$}(P); \draw[e] (jD)--node[tl,pos=.4]{$1/D$}(P);
\node[lab,anchor=west] at (-0.2,3.0) {\textbf{ordinary agent}};
\node[mach] (Og) at (9.9,0) {own};
\node[mach] (A1) at (11.4,0) {alt.\ $1$};
\node[mach] (A2) at (12.9,0) {alt.\ $2$};
\node[job] (Jg) at (11.4,1.5) {};
\draw[e] (Jg)--node[tl]{$1$}(Og); \draw[e] (Jg)--node[tl]{$1$}(A1); \draw[e] (Jg)--node[tl]{$1$}(A2);
\node[lab,anchor=west] at (9.4,3.0) {\textbf{gate}};
\end{tikzpicture}
\caption{Jobs (circles) and their eligible machines (rectangles), labeled by processing times. Left: a nonroot ordinary agent has a unit job eligible on its private machine and the machine of its own good, and $D$ jobs, each eligible on the machine of one outgoing good with time one and on the private machine with time $1/D$. Right: a gate has a unit job eligible on the machine of its own good and the machines of its at most two alternatives. The machines labeled out and alt are the machines of other agents' own goods or of terminal goods.}\label{fig:makespan}
\end{figure}

\thmmakespan*
\begin{proof}
We specialize the two-value reduction of \citet{blmrs} to the allocation network of \Cref{goods}. We give the full construction to enforce the eligibility bound. The optimum makespan $C_{\max}^*$ satisfies
\[
  \text{yes}\ \Longrightarrow\ C_{\max}^*=1,\qquad
  \text{no}\ \Longrightarrow\ C_{\max}^*>2-1/A .
\]

First reduce the number of alternatives of a gate to at most two. Replace its alternatives by the leaves of a binary tree. The root is the original gate, and every other internal vertex is a new gate with its own new good. The alternatives at an internal vertex are the own goods of its internal children and the original alternatives represented by its leaf children. A gate losing its own good can follow a path to any desired original alternative, leaving gates off the path with their own goods. Conversely, at any positive minimum utility, a root that loses its good forces a path of displacements to an original alternative. Contracting these paths, and letting each gate that still holds its original good keep it, recovers an allocation at the same threshold up to one. The trees are private to the gates and their total size is linear in the number of alternatives.

Make one machine for every good, including terminal goods, and one private machine for each ordinary agent. Introduce the following jobs.
\begin{itemize}
\item A gate has one unit job eligible on its own good and on its alternatives.
\item Each ordinary agent has a unit job eligible on its private machine and its own good. The root has no own good, so its unit job must run on its private machine.
\item For each of the $D$ outgoing goods of an ordinary agent, create one job. It takes time $1/D$ on the agent's private machine and time $1$ on the machine of that good.
\end{itemize}
Every unlisted processing time is infinite. Every job has at most three eligible machines. \Cref{fig:makespan} shows the jobs of an ordinary agent and of a gate.

In a yes instance, schedule each gate's job on its allocated good. If an ordinary agent keeps its own good, put the unit job there and the $D$ other jobs on its private machine. If it takes all outgoing goods, put the unit job on its private machine and send the other jobs to their respective goods. This realizes makespan one, which is optimal because of the root's unit job.

Conversely, in a schedule of makespan at most $2-1/A$, each good machine holds at most one job. Assign each such occupied good to the agent of that job. A gate or an ordinary agent whose unit job is on a good receives value one. At an ordinary agent whose unit job is on the private machine, the remaining capacity there is at most $1-1/A$. At least $D/A$ of its other jobs must therefore be on good machines. This gives every agent utility at least $1/A$, impossible in a no instance.

The transformation is polynomial in the size of the allocation network. For fixed $\eps$, take $A\ge1/\eps$. Testing the returned schedule against $2-1/A$ then distinguishes the two cases. For Clique, take $t=k$ and $H$ a sufficiently large constant times $\log(2V)+k^6$ in \Cref{grouping}. This gives time $2^{O(k^6)}V^{O(1)}$ and hence $\mathrm{FPT}=\mathrm{W[1]}$. For SAT, take $t=\lfloor N^{1/4}\rfloor$ and $H$ a sufficiently large constant times $N/t$. Then $\log A=\Omega(H/t^3)$ suffices and the time is $2^{O(N^{3/4})}$. The hidden constants may depend on $\eps$ and the polynomial degree of the approximation algorithm.
\end{proof}

\subsection{Directed Steiner Tree}\label{dstsection}
Our second application is to network design.

\begin{problembox}{Directed Steiner Tree}
\textbf{Input:} a directed graph with nonnegative arc costs, a root and a set of terminals, each reachable from the root.\par
\textbf{Output:} a set of arcs that contains a directed path from the root to each terminal.\par
\textbf{Goal:} minimize the total cost of the chosen arcs. In the unweighted version, every arc has cost one.
\end{problembox}

Let $k_{\rm T}$ be the number of terminals. For every fixed $\eps>0$, \citet{zelikovsky} gave a polynomial-time $O_\eps(k_{\rm T}^\eps)$-approximation for acyclic graphs, \citet{ccc} extended it to all directed graphs, and \citet{gll} gave a quasipolynomial-time $O(\log^2 k_{\rm T}/\log\log k_{\rm T})$-approximation. Whether a polylogarithmic approximation is possible in polynomial time is a longstanding open question \citep{cj}. We now prove \Cref{dst}. For factors measured in the number of terminals, use \Cref{effective} with that size parameter in place of $|V|$.

\thmdst*
\begin{proof}
We use the equality constraints of \Cref{pack}. In Santa Claus, a low utility threshold allows the allocation to keep only a fraction of the outgoing goods at each branching step. Those fractions multiply along a path. Here all terminals must be reached. We instead charge for each choice vertex and final state used by the tree, which allows a shorter code.

\paragraph{Costs and gap.}
Take the graph $G$ of \Cref{sound}, rooted at the empty state, with all $D^{3J}$ terminals required. First check reachability from the root. If a terminal is unreachable, completeness rules out a yes instance, so reject immediately. We call the approximation algorithm only on feasible instances. Give each arc entering a stage-$i$ choice vertex cost $D^{-(2i-1)}$, and each arc entering a final state cost $D^{-2J}$. All other arcs have cost zero. A yes instance has a tree of cost $J+1$ by the counts in \Cref{sound}.

In a no instance, prune any feasible subgraph to a rooted out-tree spanning the terminals, without increasing its cost. For example, retain one incoming arc from a reachable predecessor of each reachable nonroot vertex. Acyclicity ensures that every such vertex remains reachable. This ensures a unique history at every choice vertex and final state, as required by \Cref{count}. With its notation, the tree has cost
\[
 W=\sum_{i=1}^J \frac{u_i}{D^{2i-1}}+\frac{u_{\rm fin}}{D^{2J}} .
\]
Since $\mu=1$, that lemma gives $1\le q^{-r/32}W$. Thus every feasible subgraph costs at least $q^{r/32}$.

\paragraph{Unit costs.}
Let $e_G$ be the number of arcs of $G$ and set $\Lambda=(e_G+1)D^{2J}$. Replace each arc of cost $w$ by a path of $1+\Lambda w$ unit arcs with private internal vertices. This length is integral. Write $M$ for the vertex count after subdivision, which is $|V|$ in \Cref{dst}. The graph remains acyclic. A solution of cost $W$ lifts to one of cost at most $\Lambda W+e_G$. Conversely, a solution of cost $W'$ projects to one of cost at most $W'/\Lambda$, since only complete paths can help reach terminals. Comparing the returned cost with $\Lambda q^{r/32}$ distinguishes the cases for any factor strictly below
\begin{equation}\label{eq:dstgap}
 \frac{q^{r/32}}{J+2}.
\end{equation}

\paragraph{Choosing the code length.}
In the equality construction take $H\ge K^2$ and replace the lower bound on the requested code length by
\[
 r_0=\lceil 2^{16}H/(K')^2\rceil,\qquad K'=\lceil\sqrt K\rceil^2.
\]
Here $K$ is the number of original lists. The packing still works since $K'\lfloor r/16\rfloor\ge\lceil4H/K'\rceil$. No part of the query test, projection or terminal count uses $r\ge1024J$. We have
\[
 J=\Theta(K),\qquad s=\Theta(K),\qquad
 r=\Theta(H/K^2),\qquad Jsr=\Theta(H).
\]
By \Cref{sound}, constructing $G$ takes $2^{O(H)}$ time. Subdivision preserves this bound since $D^J=2^{\Theta(H)}$. The $k_{\rm T}=D^{3J}$ terminals give $\log k_{\rm T}=\Theta(H)=\Theta(\log M)$, so either size measure works below. The logarithm of the ratio in \Cref{eq:dstgap} is at least $c_4H/K^2-\log(J+2)$ for an absolute $c_4>0$.

\paragraph{Clique.}
Use $t=k$ in the Clique construction of \Cref{grouping}. There are $K=O(k^2)$ lists. Take $H$ a sufficiently large constant times $\lceil\log(2V)\rceil+k^4\lceil\log(2k)\rceil$, or any larger integer. The logarithm of the ratio in \Cref{eq:dstgap} is then at least $c_5(\log M)/k^4$ for an absolute $c_5>0$. By effectiveness, given $k$ we can compute a threshold above which the factor is at most $M^{c_5/(2k^4)}$. Increase $H$ by a computable function of $k$ to meet that threshold. As in \Cref{cliqueproof}, the resulting time is $f(k)V^{O(1)}$ for a computable $f$.

\paragraph{SAT.}
For a factor $C(\log M)^{\lambda_{\rm T}}$ with fixed $C,\lambda_{\rm T}$, use $K=t$ SAT groups and $H=\lceil C_0N/t\rceil$ for a sufficiently large constant $C_0$. Take $t=\lfloor c_6(N/\log N)^{1/3}\rfloor$. Choosing $c_6>0$ sufficiently small makes $H/t^2$ a large enough multiple of $\log N$ that the ratio in \Cref{eq:dstgap} exceeds $C(\log M)^{\lambda_{\rm T}}$. The time is $2^{O(H)}=2^{O(N^{2/3}(\log N)^{1/3})}$. Handle bounded sizes directly.
\end{proof}

For randomized approximations, checking feasibility and cost gives one-sided tests. With a guarantee on expected cost, take $A\ge2/\eps$ for makespan and leave a factor of two of slack in \Cref{eq:dstgap}. Markov's inequality then gives constant success probability. Truncate at a sufficiently large constant multiple of the expected running time and repeat.

\section{Open Questions}\label{open}
\begin{openquestion}[label={oq:np}]
Is it NP-hard to approximate additive Santa Claus within $2+\delta$ for some fixed $\delta>0$?
\end{openquestion}

The construction here has $\log n=\Theta(N/t)$ with $t^4\le N$ for SAT. Adjusting the number of groups alone therefore cannot make it a polynomial-size reduction.

\begin{openquestion}[label={oq:exponent}]
For an $O_b(n^{1/b})$-approximation, how should the exponent of $n$ in the running time depend on $b$?
\end{openquestion}

\Cref{main} gives exponent $O(b)$. An exponent independent of $b$, with computable prefactors, would imply $\mathrm{FPT}=\mathrm{W[1]}$ (\Cref{accuracy}). Even $o(b^{1/6})$, with a computable approximation prefactor, would give a $V^{o(k)}$-time algorithm for $k$-Clique.

\begin{openquestion}[label={oq:noncomputable}]
Does every deterministic polynomial-time $n^{o(1)}$-approximation for Santa Claus imply $\mathrm{FPT}=\mathrm{W[1]}$?
\end{openquestion}

Without a computable cutoff, the reduction can still recognize a sufficiently good allocation (\Cref{cliqueproof}). The difficulty is to decide within fixed-parameter time when a low value certifies a no instance.

\FloatBarrier
\begingroup
\small
\setlength{\bibsep}{2pt}
\bibliography{santa-claus}
\endgroup

\clearpage
\appendix
\section{Individual Guarantees and Conditional Symmetry}\label{individual}
The minimum utility in a realized allocation and the utility of a particular agent under a lottery are different objectives. A single lottery can give a strong guarantee to each agent even when their favorable outcomes do not coincide. This is in the spirit of best-of-both-worlds fairness, which seeks a lottery over allocations that is fair ex ante and whose realized allocations are approximately fair ex post \citep{afsv,bef}. In \Cref{lottery}, every agent receives expected utility at least $\OPT$, and the ex post guarantee holds for each agent with probability greater than $1-\eps$ at threshold $\eps\OPT$, rather than in every realized allocation.

\citet{ks} study maximizing the minimum \emph{expected} utility. For additive utilities, the utility guarantee of \citet{bckm} bounds how much an agent's realized utility varies across the support of a lottery implementing a fractional assignment. Applying this guarantee to capped values yields the following proposition. We include the short rounding argument for completeness. For the deterministic conclusion, \citet{golovin} previously obtained a fraction of at least $1-1/k$ at threshold $\OPT/k$ for each positive integer $k$.

\begin{proposition}[A lottery and a deterministic allocation]\label{lottery}
In deterministic polynomial time we can compute a single lottery of polynomial support such that, simultaneously for every agent $i$ and every real $0<\eps\le1$,
\[
 \E[v_i(A_i)]\ge\OPT,\qquad
 \Pr[v_i(A_i)\ge\eps\OPT]>1-\eps.
\]
For each specified $0<\eps\le1$ we can deterministically find an allocation in which more than $(1-\eps)n$ agents receive at least $\eps\OPT$. In particular, strictly more than half can receive at least $\OPT/2$.
\end{proposition}
\begin{proof}
For a target $T>0$, cap each value at $T$ and find a fractional assignment giving every agent capped utility at least $T$. This is a linear feasibility problem. Its feasibility is monotone in $T$ because each normalized coefficient $\min\{v_{ig}/T,1\}$ decreases with $T$. It is feasible at $\OPT$, since capping individual goods at $\OPT$ preserves that target in an optimal allocation. To find a feasible $T\ge\OPT$, multiply the input by a common denominator, binary search on the integer grid up to the sum of all scaled values, and scale back. The denominator has polynomial bit length. The case $\OPT=0$ is immediate.

Use the slot construction of \citet{st}. For each agent sort the fractions in nonincreasing order of capped value and pack them consecutively into unit slots, splitting fractions as necessary. Fill each last incomplete slot with a private dummy of value zero. These fractions form a bipartite fractional matching saturating the slots. Decompose it in polynomial time into a convex combination of integral matchings saturating all slots and using only positive edges. For example, add dummy rows to complete the matrix to a doubly stochastic one and apply the Birkhoff--von Neumann decomposition. Assign each real matched good to its slot's agent.

For an agent let $Z$ be her realized capped utility. It has mean at least $T$. If $a_j,b_j$ are the least and greatest values in slot $j$, then $a_j\ge b_{j+1}$. Therefore the range of $Z$ has width at most $\sum_j(b_j-a_j)\le b_1\le T$. Write $p_\eps=\Pr[Z<\eps T]$. If $p_\eps>0$, every outcome has value less than $\eps T+T$, so
\[
 T\le \E Z < p_\eps\eps T+(1-p_\eps)(\eps T+T).
\]
It follows that $p_\eps<\eps$, also true for $p_\eps=0$. The original utilities dominate the capped ones. Finally, the expected number reaching $\eps T$ exceeds $(1-\eps)n$. Choose the support allocation maximizing this count. This test uses the computed $T$ and needs no access to $\OPT$.
\end{proof}

\subsection{Preserving symmetry within a requested bundle}
The preceding proposition allows the lottery to correlate the choices of all agents. We next prescribe independent requests and ask what can be guaranteed conditional on one agent's entire request. This gives a different guarantee, applicable to a fractional assignment of bundles supplied as input.

\begin{proposition}[Conditional symmetry]\label{configs}
For each agent $i$, let $B_i$ have a given finite distribution over bundles with rational probabilities. Suppose $\sum_i\Pr[g\in B_i]\le1$ for every good $g$. A randomized algorithm running in expected polynomial time can sample the $B_i$ independently from these distributions and allocate pairwise disjoint subsets $Y_i\subseteq B_i$ such that, for every agent $i$ and every bundle $B$ with $\Pr[B_i=B]>0$,
\[
 (Y_i\mid B_i=B)\ \stackrel{\mathrm{law}}{=}\ (B\setminus Y_i\mid B_i=B).
\]
Consequently, conditional on $B_i=B$, agent $i$ receives at least half of $v_i(B)$ with probability at least $1/2$.
\end{proposition}
\begin{proof}
For $n=1$, keep the entire request or discard it with equal probability. For $n\ge2$, consider the infinite tree in which every vertex has one incident edge of each color $i\in[n]$, and distinguish a vertex $o$. Independently label each edge of color $i$ by a sample from agent $i$'s distribution. The labels incident to $o$ are the requests $B_i$.

For a good $g$, keep the edges whose labels contain $g$. The component of $o$ is finite almost surely. Indeed, write $p_i=\Pr[g\in B_i]$ and $\sigma=\sum_i p_i\le1$. After arriving along a kept edge of color $i$, the expected number of descendants two generations further away is
\[
 \sum_{j\ne i}p_j(\sigma-p_j)\le\sigma^2-\sum_jp_j^2\le1-1/n.
\]
The expected number one generation further away is at most one. Summing geometric bounds for even and odd generations gives expected component size $O(n)$.

Independently for each good conditional on the labels, choose a uniform vertex of its component at $o$ and orient the component away from that vertex. If an edge enters $o$, allocate the good to its color. There is at most one such edge. Condition on label $B$ on the edge of color $i$ incident to $o$. For every $g\in B$, both endpoints of this edge are in the same component for $g$. Reflect the tree across the edge by the color-preserving automorphism exchanging these endpoints. The conditional law of labels and the joint law of uniform choices for the relevant components are invariant. The reflection exchanges receiving and losing each good of $B$ through this edge. This proves the joint symmetry. At least one of two complementary subsets has at least half the value.

Explore only the components needed at $o$, sampling each edge label once and reusing it across goods. At most $n$ labels are queried at each explored vertex, for $O(mn^2)$ expected label queries.

To bound the bit complexity, every fixed moment of the component size is polynomial in $n$. To see this, truncate the exploration at an arbitrary depth and count descendants in steps of two generations. After a kept edge there are at most $n^2$ grandchildren, with mean at most $1-1/n$. Conditional on these two generations, the descendant trees of the grandchildren are independent. In the expansion of the $j$th power of the subtree size, terms involving the $j$th power of a single grandchild's subtree size therefore contribute in expectation at most $1-1/n$ times the maximum $j$th moment at the preceding truncation depth, over incoming colors. All other terms are bounded by a polynomial in $n$ by induction on $j$. Summing the geometric series gives a polynomial bound uniform in the truncation depth. Removing the truncation and summing over the at most $n$ initial branches and $m$ goods preserves polynomial moment bounds.

The explored tree can be stored and traversed in time polynomial in its size and the input length. For a rational distribution use a common denominator and sample a uniform integer by rejection, as we also do to choose a uniform component vertex. The denominator has polynomial bit length, and each draw needs fewer than two trials in expectation. This gives expected polynomial bit complexity.
\end{proof}

\end{document}